\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Parabolic reduction and diagonal degree tests for Lusztig's conjectures},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{Parabolic reduction and diagonal degree tests for Lusztig's conjectures}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08; Secondary 20F55}
\keywords{Hecke algebra, Kazhdan--Lusztig cell, parabolic subgroup, unequal parameters}
\begin{document}
\begin{abstract}
Lusztig's conjectures relate the leading coefficients of Hecke algebra
products to Kazhdan--Lusztig cells.
The largest degree at a given output can exceed every intrinsic value
of a factor in a finite standard parabolic.
For positive integral weights in finite rank, we reduce Lusztig's conjectures to maximal 2-spherical standard parabolics.
We characterize the finite parabolic formula for the \(a\)-function and derive a finite sufficient test for P2 under this formula.
\end{abstract}
\maketitle
\section{Introduction}

The canonical basis of a Hecke algebra defines the left, right and
two-sided cells of its Coxeter group \cite{KL,LusztigBook}.
Lusztig's $\ba$-function measures the largest degree of a structure
constant with a prescribed output. In finite rank Chen and Hu
proved that the degrees are bounded \cite{CHbound}, and Tang
proved the sharp global bound \cite{TangSharp}. To determine
an individual value, one can look for a reduced factor lying in
a finite standard parabolic. Lusztig conjectured in
\cite[\S13.12(a)]{LusztigFirst} that the largest value on
such factors is the value of the word. With P12 one may
compute each factor value in its finite parabolic.
Belolipetsky and Gunnells considered this formula in
\cite[Hypothesis~2.3]{BGCells}. The revised conjecture
\cite[\S13.12]{LusztigBook} asks whether every two-sided
cell meets a finite standard parabolic.
Shi's example in type $\widetilde A_{10}$ shows that the resulting
maximum can be too small \cite[Theorem~4.1]{ShiCounter}.
The formula does hold in the complete-graph, right-angled and
hyperbolic rank-three cases of \cite{XieComplete,GaoXie}.
Guilhot's formulation in terms of components of level sets
connects the degree question to the determination of cells
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}.

A second choice of subgroups comes from the presentation of the
group. A missing finite exponent gives an amalgam of standard
parabolics \cite{MTvisual,Caprace,SerreTrees}.
The normal form alternates between the two factors, but consecutive
factors in a reduced word can share letters in the common
parabolic. Geck's induction theorem and its relative and generalized
forms control one parabolic action at a time
\cite{GeckInd,GeckRelative,GuilInd}. For the two bar corrections
in a parabolically induced bimodule see
\cite[Lemma~3.1]{TangP} and \cite[Lemma~4.4]{TangAff}.

Tang's research notes \cite{TangArchive} contain several direct
precedents. Round~11, \S\S4--8 of the note on descending
parabolic sources, proves P15 when the corresponding integral
ideals span a level. Round~10, \S1 of the note on factor lower
bounds, uses a higher ideal in the ambient algebra. Round~18,
\S\S1--5 and \S9, (9.1), of the note on pointwise support,
establishes the lower bound for a spherical factor at positive
integral weights without that ambient assumption. The companion
note on bounded sources, \S\S1--5, extends the support statement to
possibly infinite parabolics satisfying P1--P15 with a uniform
intrinsic degree bound. For spherical factors we give a proof
by orthogonal projection for nonnegative ordered weights,
with a bound on each coefficient and a necessary condition for
equality. Rounds~16 and~17 treat free products and prove closure
under amalgamation when the common parabolic is finite or when
both factors have finite sets of distinguished elements.
The graph product argument of round~16 also gives the
maximum over antichains at positive integral weights for
factors satisfying P1--P15 with finite degree bounds
\cite[round~16, graph product candidate proof, \S\S5--10]{TangArchive}.
Our argument works with an arbitrary common standard parabolic and
arbitrary distinguished sets. It also identifies the first
parabolic block determining a right cell.

At a fixed weight we use the degree and leading-ring results
of \cite{SeriesII}. For variation of parameters the relevant
comparisons are the finite and affine constructions in
\cite{ZS,ZFinite,ZAffine} and the refinement and transfer
theorems in \cite{SeriesIII,SeriesIV}. The distinction matters for
the tests below. The diagonal test concerns one positive integral
weight. Transfer concerns a pair of weights related by an
order-preserving specialization.

Let $(W,S)$ have finite rank, let $\ell$ be its length function
and fix a positive integral weight $L$, constant on conjugate
simple generators. A subset $D\subseteq S$ is \emph{2-spherical}
if $st$ has finite order for every distinct $s,t\in D$. Write
$W_D=\langle D\rangle$ and let $\ba_D$ be Lusztig's function in
$W_D$ for the restricted weight. A factorization
$w=u\cdot h\cdot v$ means that lengths add. Write $m_L(w)$ for
the maximum of $\ba_D(h)$ over such factorizations with
$h\in W_D$ and $W_D$ finite.

\begin{theorem}[Parabolic reduction]\label{th:mainV}
Let $\mathcal M$ consist of the maximal $2$-spherical subsets of
$S$. Lusztig's properties {\rm P1--P15} hold in $W$ if and only
if they hold in every $W_D$ with $D\in\mathcal M$. In that case
\[
 \ba_L(w)=
 \max\{\ba_D(h):D\in\mathcal M,\ h\in W_D,\ w=u\cdot h\cdot v\},
\]
and each attaining factor belongs to the two-sided cell of $w$.

The more restrictive equality $\ba_L=m_L$ is equivalent to the
successive diagonal degree tests of Theorem~\ref{th:gramtest}.
It implies {\rm P1, P4} and {\rm P15}. Under this equality,
the finite length test of Theorem~\ref{th:korderp2} suffices
for {\rm P2}.
\end{theorem}

Section~\ref{sec:pre} fixes conventions and recalls the results
on parabolic induction, degrees and specialization.
Section~\ref{sec:factorcriterion} proves the second part of
Theorem~\ref{th:mainV} and studies the shortest possible failure
of the diagonal test. Section~\ref{sec:visual} proves the first
part in Theorem~\ref{th:twosph} and describes the one-sided
cells. Section~\ref{sec:motions} bounds diagonal products by
common inversions. The finite calculations for the length criteria are included in Section~\ref{sec:factorcriterion}.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}
\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. The support $\operatorname{supp}(w)$ is the
set of letters in any reduced expression for $w$. It is
well defined by the word property. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

We use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.
More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by \cite[\S6]{LusztigBook}, also \cite[(2.3)]{SeriesII}.
Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction, as in \cite[Proposition~6.4]{LusztigBook}.
By \cite[\S\S4--5]{LusztigBook} the recursion for $p_{z,w}$
uses only bar coefficients within $[z,w]$. For a simple reflection $s$ we have $C_s=T_s+v^{-L(s)}$ at positive weights,
and for $sx<x$ we have $C_sC_x=(v^{L(s)}+v^{-L(s)})C_x$
\cite[\S6]{LusztigBook}.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. In finite rank, at
bounded input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
Chen and Hu \cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
give a uniform bound, depending only on $(W,S)$, for the
number of times a descent can be retained in the standard
basis expansion along a reduced word. In particular integral
weights have a finite degree bound, also at zero coordinates
where a retention gives zero. A \emph{fold} or retention means
taking the scalar term $(v^{L(s)}-v^{-L(s)})T_w$ when expanding
$T_wT_s$ at a descent. In
\cite[Theorem~B.1 and (B.2)]{CHbound} the proof assigns
to a standard product path ending at $z$ a set of positive
roots sent to negative roots by the second input and by $z$.
With our convention they belong to the inversion sets of the
inverses of those two elements. Distinct
roots in that set have pairings of absolute value less
than one.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. At a specified weight the same labels refer only to that
weight. A level is a fibre of $\ba$. A coefficient operator
of an action in a given basis is the integer matrix obtained
by taking one fixed Laurent coefficient of the action matrix.
An action of the Hecke algebra has such matrices for every
algebra element and every exponent.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ acts by right multiplication as the coordinate
projection onto $D$ and by left multiplication as the
projection onto $D^{-1}$. We call these projections selectors. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
For completeness, P3 requires, for every $y$, a unique
distinguished $d$ with $\gamma_{y^{-1},y,d}\ne0$.
In that case P5 gives $\gamma_{y^{-1},y,d}=n_d=\pm1$.
Property P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.
The graph assertion and the equal-value comparison use P15
only on the level under consideration. In fact, for elements
on one level, P4 forces every intermediate vertex of a
comparison to stay on that level. We use
$\langle u,v\rangle=\tau_J(v^*u)$ and
$\|u\|^2=\langle u,u\rangle$ there. These are the usual
coordinate pairing and squared norm by~\eqref{eq:weakorth}.
For a two-sided comparison the relevant graph is the union
of the left and right graphs.

For type $A$ at positive weight we use the description in
\cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
Row insertion of a permutation in one-line notation
gives its insertion and recording tableaux. In each
row replace the first entry larger than the incoming
letter, inserting the displaced entry into the next
row. Append at the end if there is no larger entry,
and record the step in the new box. A two-sided
cell is specified by the shape, a left cell by the
recording tableau and a right cell by the insertion
tableau. For shape $\lambda$ at common weight $b>0$
the value is $b\sum_i(i-1)\lambda_i$. Indeed Geck uses
the conjugate shape, and the longest element of the
Young subgroup with block sizes $\lambda'_j$ has length
$\sum_j\binom{\lambda'_j}{2}=\sum_i(i-1)\lambda_i$.
The distinguished elements are the involutions.
Within a shape the leading basis multiplies as matrix
units with these row and column indices, up to the
sign of the intermediate distinguished element.
For permutations the lengths of the first row and
first column are the maximum lengths of increasing
and decreasing subsequences, respectively
\cite{Schensted}. When a permutation $w$ has no
decreasing subsequence of length three, its inversion
number equals half its total displacement,
$\ell(w)=\frac12\sum_i|w(i)-i|$, by
\cite[Theorems~1.1, 1.4 and Remark~1.2]{PetersenTenner}.

We will use the finite classification
\cite[Ch.~2]{Humphreys}, in particular the irreducible
spherical triples $A_3,B_3,H_3$. At a common positive
weight $b$ the seven two-sided cells of $H_3$ have values
$0,b,2b,3b,5b,6b,15b$ and respective sizes
$1,18,25,32,25,18,1$ by \cite[\S8, type $H_3$]{MMMTZ}
and \cite[Example~5.1, (5.1), arXiv~v3]{RT}.

For later root estimates we recall Moreau's decomposition
\cite[p.~274]{Moreau}. In a Euclidean space let $C$ be a
closed convex cone, with polar $N$ given by $(v,c)\le0$
for all $c\in C$. If $u_C,u_N$ are the nearest points to
$u$ in these cones, then $u=u_C+u_N$ and $(u_C,u_N)=0$.

A ring, possibly without identity, is right
$s$-unital if $x\in xR$ for every element $x$ of the
ring $R$. Equivalently every finite list admits a
common $u\in R$ such that $xu=x$ on the list
\cite[Proposition~2.11]{Nystedt}. The involution will
give the left version as well. Higman's lemma
\cite{Higman} says that words in a finite alphabet
ordered by subword inclusion have no infinite
antichain, that is, no infinite set of pairwise
incomparable words. By taking reduced words and
using the subword criterion \cite[Theorem~2.2.2]{BjBr},
every Bruhat antichain in $W$ is finite.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

In particular \eqref{eq:zero} identifies the entire set of
possible degrees at $xg$ with the intrinsic set at $x$, since
each intrinsic product is obtained with first group component
$1$ and second component $g$. Thus attainment descends to
$\widetilde W$ and $\ba(xg)=\widetilde{\ba}(x)$ whenever
either value exists. The trace on $\widetilde W$ is unchanged
and vanishes elsewhere, as follows also from standard
coordinates. If (T) holds on $W$, it holds on $\widetilde W$
by restriction of the trace, the comparisons and the leading
products. A reduced expression for $xg$ projects to a reduced
expression for $x$ by omitting the zero letters and conjugating
each remaining letter by the product of the preceding zero
letters. This follows from the length count above.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), comparisons in $W$ reduce by \eqref{eq:zero} to
comparisons in the positive system up to the action of $G$.
Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J[1_G]$, where $[1_G]$ denotes the identity
component of this crossed product. The idempotent of
$G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

For the zero-weight extension see
\cite[\S2.7, (2.8)]{SeriesII}. The parabolic equivalences
lift by induction. In particular if $b\sim_R^{W_K}b'$
and $x\in W^K$ then $xb\sim_R xb'$, using the filtration
of the right $\HH_K$-module by representative length.
The parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. It follows that
the intersection of a right cell with $W_K$, if nonempty,
is a single right cell there. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Positive factor formulas}\label{sub:markers}
We specify the cell descriptions used in the examples and
applications. A complete Coxeter graph here means
$m_{st}\ge3$ for all distinct $s,t$, allowing $\infty$.
A right-angled system has off-diagonal exponents $2,\infty$.
For a positive ordered weight call each spherical longest
element $w_K$ \emph{active}, with $F_L(w_K)=L(w_K)$.
This includes $1$ and the simple letters. If $m_{st}=2k\ge4$
is finite and $L(s)>L(t)$, also declare the alternating
word $d=tw_{\{s,t\}}$ of length $2k-1$ active, with
\[
        F_L(d)=L(s)+(k-1)(L(s)-L(t)).
\]
It begins and ends with $s$. In a right-angled system the
active elements are exactly the longest elements on
sets of mutually commuting letters, called cliques.
In a complete graph or an irreducible
infinite nonaffine system of rank three, finite standard
parabolics have rank at most two.

\begin{proposition}[Xie and Gao--Xie]\label{prop:factor}
For a complete graph, a right-angled system or an irreducible
infinite nonaffine system of rank three, the integral hypothesis
holds at positive weights. At positive integral weights one has
\begin{equation}\label{eq:factors}
 \ba_L(w)=\max\{F_L(d):d\text{ active and a factor of }w\}.
\end{equation}
Each right cell has a unique shortest member $h$, a prefix of
every member. All its proper prefixes have strictly smaller
value, and $h$ ends in an active $d$ attaining its value.
Right cells are the connected components of the graph of
right simple steps at constant value. For complete graphs
each level is a single two-sided cell.
\end{proposition}
For complete graphs use
\cite[Theorems~6.13, 7.3 and~8.2]{XieComplete}.
For right-angled systems apply
\cite[Theorems~9.5--9.6 and B.1]{XieComplete},
using Theorem~B.1 on every standard parabolic.
In rank three \cite[Theorem~9.1]{GaoXie} gives P1--P15.
We use the cell formula of
\cite[\S3 and Theorem~9.2(1)--(3)]{GaoXie} only for
$S=\{r,s,t\}$ with $m_{rt}=2$ and
$1/m_{rs}+1/m_{st}<1/2$, where $1/\infty=0$.
For the shortest prefixes and the extension to positive
ordered weights see \cite[Proposition~2.2 and the
paragraph following Example~3.3]{SeriesII}.

\subsection{Finite parabolics and factor values}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
Here \cite{EW} supplies the equal-parameter positivity,
\cite{Giso} treats the dihedral groups and $F_4$, and
\cite[Theorem~4.1]{TangP} treats $B_n$. In rank at most
three the result also follows from
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

We use the dihedral description in \cite[Table~1]{Guilhot}.
At positive weights the longest and identity elements
are singleton cells. When the weights are equal and the
exponent is at least three, the other words have the common
simple value. At exponent $2k\ge4$ with $L(t)>L(s)>0$,
two further singletons are $s$ and the alternating word of
length $2k-1$ beginning in $t$. Their values are $L(s)$
and $kL(t)-(k-1)L(s)$, respectively. The remaining words
have value $L(t)$. In either nonsingleton part the right cells
are specified by the first letter and the left cells by the
last. Exponent two is a direct product of rank-one groups.
These finite descriptions carry over to positive ordered weights
by the sign tests of Lemma~\ref{lem:sign}.

For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

The finite parabolic maximum of a nonnegative
ordered weight is
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d): d\in W_K,\ W_K\text{ finite},
                       \ d\text{ a factor of }w\}.
\end{equation}
The value in the maximum is intrinsic to $W_K$.
The proposed description by components of these fibres
is \cite[Conjecture~3.3 and Remark~5.6]{Guilhot}.
Finite groups have (H1)--(H4) at every nonnegative
ordered weight, by the positive results above, the
zero-weight reduction of Section~\ref{sub:zero} and
\cite[Theorem~3.1]{SeriesII}. For a direct product the
bases multiply, the cell relations are componentwise
and the values add.

\subsection{Degrees in a quotient by higher values}\label{sub:crit}

We recall the part of Xie's descending argument that works in
arbitrary type \cite[Assumptions~3.1 and~3.5, Lemmas~3.2--3.8]{XieComplete}.
Fix a positive integral weight and an integer $N\ge0$. Suppose
the set of indices with $\ba>N$ is lower for the two-sided
preorder. Factor out its canonical span. Denote the surviving
canonical vectors by $c_w$ and the images of all standard
vectors by $\mathsf T_w$. The surviving standard vectors are a
basis. Their transition to the canonical basis is unitriangular
with strictly negative off-diagonal degrees. Thus vector degrees
and highest coefficient vectors are unchanged. A discarded
standard vector has strictly negative degree in this quotient.
Each product $\mathsf T_x\mathsf T_y$ has degree at most $N$.
For surviving inputs its coefficient vector at $N$ agrees with
that of $c_x c_y$, and for a discarded input this vector is zero.

If P1, P4 and P8 hold at outputs of value greater than $N$,
the coefficient at degree $N$ in the surviving product is
cyclic in the two inputs and the inverse output. A nonzero
coefficient requires all three values to equal $N$ and gives
the three cell relations of P8
\cite[Lemma~3.7(ii)--(iv)]{XieComplete}. In particular the
product obtained by extracting this coefficient need not be
used with any ambient assumption on P2. The two-dimensional
conditions of \cite[Conjecture~9.3]{XieComplete} and
\cite[Conjecture~3.1]{GaoXie} include a bound on all pairs of
inputs. We will test only the products indexed by $x^{-1},x$.

\subsection{Normal forms for two overlapping parabolics}\label{sub:visualpre}

Call a subset $D\subseteq S$ \emph{2-spherical} if every
pair in $D$ has finite exponent. The presentation diagram
has an edge for each such pair, including the commuting
pairs. A spherical subset is one with $W_D$ finite.
Fix a decomposition
\begin{equation}\label{eq:visual}
 S=A\cup B,\qquad I=A\cap B,\qquad
 m_{st}=\infty\quad(s\in A\setminus I,\ t\in B\setminus I).
\end{equation}
We take both $A,B$ proper. The presentation gives
the visual amalgam $W=W_A*_{W_I}W_B$ of
\cite[p.~174 and Lemma~4]{MTvisual}. For the split
obtained by omitting opposite ends of an infinite
pair see also \cite[\S1.1]{Caprace}. Condition
{\rm(FC)} of Charney and Davis \cite[\S4]{CD} means
that every 2-spherical subset is spherical. In
\eqref{eq:visual}, $I$
may be empty, or $W_I$ may be infinite. The normal form
theorem for amalgamated products
\cite[Chapter~I, \S1, Theorem~1]{SerreTrees}, using
inversion if necessary, gives a unique expression
\begin{equation}\label{eq:vnormal}
 w=x_1\cdots x_m c,\qquad
 x_i\in (W_{D_i}\cap W^I)\setminus\{1\},\quad
 c\in W_I,\quad D_i\in\{A,B\},\quad D_i\ne D_{i+1}.
\end{equation}
Here the $x_i$ are the syllables in this normal form.
Lengths add since moving a final $W_I$-factor to the
next group, combining adjacent factors and removing
trivial representatives never increase total length.
Start with a reduced expression to see equality.

For later use, the $i$th syllable together with the
largest possible adjacent parts in $W_I$ is
\begin{equation}\label{eq:vblock}
 \begin{gathered}
 p_i=x_1\cdots x_{i-1},\quad y_i=x_{i+1}\cdots x_m c,
 \qquad k_i=x_i\pi_I(y_i),\\
 w=p_i\cdot k_i\cdot q_i,\qquad
 q_i=\pi_I(y_i)^{-1}y_i,\qquad p_i,q_i^{-1}\in W^{D_i}.
 \end{gathered}
\end{equation}
Indeed a nonempty product of successive representatives
ending on the other side is shortest on the right for
$D_i$. Multiplication by any element of $W_{D_i}$
then adds lengths by~\eqref{eq:vnormal}. For the suffix
use inversion, or normalize $y_i$ from the opposite
end. Equivalently factor out the initial $W_I$-part
of $y_i$ and observe that the remaining first block,
if present, is on the other side and has no initial
letter in $I$. Conversely, if $p,q^{-1}\in W^D$
and $k\in W_D\setminus W_I$ for $D=A$ or $B$, then
$p k q$ adds lengths and gives just such a block.
To see this, a normal form starting on the side
opposite $D$ with trivial $I$-prefix can be appended
to $k=x h$ with $x\in W_D\cap W^I$, $h\in W_I$.
Moving $h$ through the new form adds lengths by
minimality and leaves the nontrivial syllables on
the same respective sides. The assertion on $p$
follows from its right minimality. This description
also shows that inversion reverses the list of
$k_i$ and inverts its entries.

A useful special case of the parabolic coset rule
is that $\pi_D(w s)$ equals $\pi_D(w)$ or
$\pi_D(w)r$ for a simple $r\in D$ conjugate to $s$.
Indeed if $w=h\cdot q$ with $h=\pi_D(w)$, either
$q s$ is again left minimal or $q s=r q$. Also
$\pi_I\pi_D=\pi_I$ when $I\subseteq D$.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. For a cell
or a level the coordinate projection in the canonical
basis is denoted by $p_E$. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

At an integral weight suppose $\alpha:W\to\Z$ is
invariant under inversion, weakly increasing down the
two-sided preorder and satisfies
\[
       \deg h_{u,v,w}\le\alpha(w)\le\Delta(w)
                      \qquad (u,v,w\in W).
\]
Then $\alpha=\ba$ and {\rm(T)} holds
\cite[Lemma~4.1]{SeriesII}. In particular P1 and P4
suffice for {\rm(T)} in this case. At any fixed ordered
weight {\rm(H1)--(H4)} pass to every standard parabolic
\cite[Proposition~3.4]{SeriesII}.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight. A useful
pointwise version of the same proof needs only the following
assumption. For each finite list of lattice elements there
is a single integral weight with the same signs on that list
at which {\rm(H1)--(H4)} hold. Include all coordinates in
the list. For a fixed $w$ test its detecting product, which
has finite support. To compare any other coefficient at $w$
with the proposed value, add that comparison and the
attaining product $C_w C_{d_L(w)}$ to the same test.
For cells add any given pair of finite comparison paths in
both directions. Conversely the two detector products give
the two comparisons with $d_L(w)$. This transfers one-sided
equivalence without any uniform bound on path lengths.
The resulting leading identities, including (H4) with the
two sets of exponents kept separate, use finitely many
products on each vector.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

For finite rank, the integral hypothesis on the relevant
zero sets gives refinement under specialization
\cite[Theorem~4.3]{SeriesIII}. If {\rm(H1)--(H4)} hold at
\emph{every nonnegative integral weight}, parabolic Schur
element comparisons give an arrangement for A(a)
\cite[Corollary~5.7]{SeriesIII}. We will also need a version
without P2. On a fixed zero set, P1 and P4 on dense integral
directions, a uniform bound on the number of values, and
{\rm(H4)} at all integral weights on that set give a finite
arrangement controlling all three partitions
\cite[Theorem~5.1]{SeriesIII}. Here density means density
of the corresponding rational rays in the relative space
of positive directions on the remaining coordinates. The
all-zero weight is a single point.
For any incidence with constant partitions on the
facets, under the corresponding integral hypotheses,
the integral filtrations are those of
\cite[Theorem~6.3]{SeriesIV}. In particular A implies B
in this setting \cite[Corollary~6.4]{SeriesIV}.

\subsection{Transfer on a common level}\label{sub:transferprior}

For a weak specialization satisfying~\eqref{eq:height},
fix a value $e$ at $X$ and write
$Q_e=M_X^{\ge e}/M_X^{>e}$ and $\bar b_w$ for the
image of $b_w$ on this level. We use the notation
of \cite[\S3.1]{SeriesIV}. If $\psi b=e$, the spans
of the $\bar b_w$ with $\ba_Y(w)\ge b$ or $>b$ are
$U_{\ge b}$ and $U_{>b}$. The projection $p_E$ onto
the canonical coordinates of an $X$-cell $E$ of value
$e$ has, when it preserves these cuts, a Bruhat
triangular matrix on the quotient, with diagonal $1_E$.
Under {\rm(H1)--(H4)} at $X$ the projection for a left
cell is the leading right action of its signed
distinguished element. We recall the transfer assertion
under the integral hypothesis on \emph{both} zero sets.
Every $Y$-cell is contained in one $X$-cell on the
corresponding side. The vectors $p_E\bar b_w$ for $w\in E$
form a basis of $V_E^X$. For a two-sided lower set $I$ at
$Y$ the submodule $F_E(I)$ is spanned by these vectors
with $w\in E\cap I$.
For nested two-sided lower sets $I'\subseteq I$ at $Y$,
if their difference consists of pairwise incomparable
two-sided cells, then
\[
 F_E(I)/F_E(I')\simeq
   \bigoplus_{D\subseteq E\cap(I\setminus I')}\spc V_D^Y,
\]
where $D$ runs through the $Y$-cells on the given side.
For a two-sided $E$ the isomorphism preserves both actions,
products and $*$. The inclusions split over the coefficient
ring and allow arbitrary base change
\cite[Lemma~3.1 and Theorem~3.3]{SeriesIV}.

For a component $D$ of the left multiplication graph
on a fixed level, put
\[
 B_D=\bigoplus_{x\in D\cap D^{-1}}\Q t_x,\qquad
 S_D=\{x\in D\cap D^{-1}:\tau_J(t_x)\ne0\}.
\]
The condition
\begin{equation}\label{eq:corneroptions}
 B_D\text{ is commutative}\qquad\text{or}\qquad
 S_D\text{ is a Bruhat antichain}
\end{equation}
is used in \cite[Lemma~4.4]{SeriesIII}, also
\cite[Lemma~3.7]{SeriesIV}. A Bruhat triangular operator sends
each basis vector to a combination of vectors weakly below
it in Bruhat order. Under {\rm(T)}, such an endomorphism
of a rational leading level that commutes with
the left multiplications compresses to a scalar on such
a $D$. If it commutes also with the right multiplications,
it is diagonal and constant on the joint components
without the condition on $D$.
\section{Finite parabolic factors and a diagonal degree test}
\label{sec:factorcriterion}

\subsection{Induction on both sides}\label{sub:doublefree}

Compare the two commuting bar corrections and the integral
source ideal in \cite[round~11, \S\S4--8]{TangArchive}.
We work with a based bimodule section $V$ of a level in
$\HH_D$ for any standard parabolic $W_D$. This means a
subquotient by two nested bimodules spanned by subsets
of the canonical basis on the level. Its basis consists
of the surviving $C_h$ and is fixed by the induced bar.
Suppose
opposite coefficient operators on $V$ commute and that
left operators preserve left cells, right operators
right cells. These conditions hold for a level under
{\rm(H1)--(H4)}. Consider
\begin{equation}\label{eq:vind}
                   \HH_L\otimes_{\HH_D} V
                              \otimes_{\HH_D}\HH_L .
\end{equation}

\begin{lemma}\label{lem:doublefree}
The module~\eqref{eq:vind} has a bar-fixed basis
differing from the initial vectors
$T_p\otimes C_h\otimes T_q$, $p,q^{-1}\in W^D$,
by terms of strictly negative degree at smaller
$\ell(p)+\ell(q)$. The left coefficient operators in
this basis preserve $q$ and the left cell of $h$.
The right ones preserve $p$ and the right cell of $h$.
The two sets of operators commute with one another.
\end{lemma}
\begin{proof}
We give the induction argument, related to the two bar
corrections in \cite[Lemma~3.1]{TangP} and
\cite[Lemma~4.4]{TangAff}. Use the bar on each tensor
factor. On $\HH_L\otimes_{\HH_D} V$ the bar of
$T_p\otimes C_h$ has this leading term with lower terms
at strictly shorter $p'$. This follows by expanding
$\overline{T_p}$ and moving the final parabolic part to the
middle. The blocks of this semilinear matrix are sums of
scalar multiples of left coefficient operators of $\HH_D$
on $V$. There is a unique change with identity diagonal
and strictly negative lower entries making the vectors
bar fixed. At each shorter length solve
$u-\overline u=r$ for an anti-invariant defect $r$ by
taking its negative part. Anti-invariance follows by
squaring the bar after the preceding corrections. Every
column uses only finitely many entries. For an infinite
middle section we include in each operator ring the sums
that are locally finite on basis vectors. These sums still
commute with the opposite operators, as is seen by applying
them to one basis vector and its finitely supported image.
The same holds for compositions.

The blocks $P_{p',p}$ of the change likewise have all
coefficients in the ring generated by the left coefficient
operators, since recursion uses addition, composition,
bar on scalars and coefficient extraction. The right
construction gives blocks $Q_{q',q}$ over the ring of
opposite coefficient operators. The two sets of blocks
commute coefficient by coefficient by the hypothesis on $V$. Use on the triple tensor the vectors
\[
       \sum_{p',q'} T_{p'}\otimes
        P_{p',p}Q_{q',q}(C_h)\otimes T_{q'} .
\]
They are fixed by bar since its semilinear matrix is the
product of the two one-sided matrices, and each correction
solves its own bar equation while commuting with the
opposite matrices. The vectors form a basis by length
triangularity. In the initial tensor basis the left
action fixes $q$, with blocks from the left action on
$V$. Only conjugation by $P$ affects it. Likewise only
$Q$ affects the right action. The same coefficient rings
contain the blocks after triangular inversion, as required.
\end{proof}

\subsection{P15 from finite factors}\label{sub:korderfactor}

Fix an ordered weight $L$ satisfying {\rm(T)}.
No ambient P2 or P15 is assumed. For a value $e$
let $\mathcal Q_e$ be the weak cut modulo the
strict cut with canonical images $c_w$ at value
$e$. For a spherical $F$ let $\mathcal Q_e(F)$
be the corresponding section in $\HH_F$.
It embeds in $\mathcal Q_e$ by P12, which follows
from {\rm(T)} by the restriction argument recalled in
Section~\ref{sub:prior} from the proof of
\cite[Theorem~4.7]{SeriesII}. We use the finite
inputs of Section~\ref{sub:affinput}, including
their passage to ordered weights. We use the
finite parabolic units as in
\cite[\S4]{TangAff} and the two inductions of
Lemma~\ref{lem:doublefree}.

\begin{lemma}\label{lem:korderunit}
Let $k\in W_F$ have value $e$, and take
$p,q^{-1}\in W^F$. On $\mathcal Q_e$ one has
\begin{equation}\label{eq:korderthrough}
                   \deg(T_p c_k T_q)\le0
\end{equation}
in the canonical basis, without any length
condition on $p k q$. Put $\widetilde t_y=t_y$
if $\ba(y)=e$, and $\widetilde t_y=0$ otherwise.
Write $f_F=\sum_j f_jt_j$ for the unit of the
finite leading section on $W_F$ at $e$. Then
\begin{equation}\label{eq:korderthrough0}
 [v^0](T_p c_k T_q)
       =\widetilde t_{p k}\Big(\sum_j f_j
                    \widetilde t_{j q}\Big),
 \qquad \widetilde t_{p k} f_F=\widetilde t_{p k}.
\end{equation}
Here the constant coordinates on the left are
read in $J[e]$ and the right side uses its product.
\end{lemma}
\begin{proof}
Work temporarily over the fraction field of $A_L$,
with the degree of a fraction given by the difference
of degrees. On $\mathcal Q_e(F)$ scale multiplication
by $v^{-e}$. The resulting multiplication table has
entries of nonpositive degree, with degree-zero
table the leading product in $W_F$. Its unit $f_F$
exists by the finite hypothesis. Lift $f_F$ with
constant coordinates. Its left and right regular
matrices have degree-zero part the identity, hence
are invertible with inverses of degree at most zero
by the determinant formula. Thus the scaled algebra
has a unit with nonpositive coordinates and constant
term $f_F$. Indeed solving for a left and a right
unit by the two invertible multiplications gives
the same element by associativity.

Consequently the ordinary finite section has a unit
$h=\sum_j h_jc_j$ with $\deg h_j\le-e$ and
$[v^{-e}]h_j=f_j$, where this coefficient means the
residue after multiplication by $v^e$. Use
\[
 T_p c_k T_q=(T_p c_k)(h T_q)
                 =\sum_j h_j(T_p c_k)(c_j T_q)
                         \quad\text{in }\mathcal Q_e.
\]
Each $T_p C_k$ and $C_j T_q$ has canonical degree
at most zero by parabolic minimality, with constant
coordinate at $p k$ and $j q$, respectively. Indeed
in standard coordinates length adds on every term
from $W_F$, and the canonical change is strictly
negative off the diagonal. On passing to the section
one discards the higher values, by P4. The product
on this section has degree at most $e$. This proves
\eqref{eq:korderthrough} and taking constant terms
gives the first formula in~\eqref{eq:korderthrough0}.
Taking $q=1$ gives the second.
\end{proof}

\begin{theorem}\label{th:korderfactor}
Suppose every $w$ of a given value $e$ has a
factor of the same value in a finite standard
parabolic. Then {\rm(H4)} holds on this level,
and the integral algebra $J[e]$ is generated as
a two-sided ideal by the elements of this level
in finite standard parabolics. The cells on all
three sides are the corresponding leading graph
components there. In finite rank there are only finitely
many two-sided cells on this level.
\end{theorem}
\begin{proof}
For each spherical $F$ use multiplication
\[
 \HH_L\otimes_{\HH_F}\mathcal Q_e(F)
           \otimes_{\HH_F}\HH_L\longrightarrow\mathcal Q_e .
\]
This is well defined by P4 and P12. In the
bar-fixed basis of Lemma~\ref{lem:doublefree} the
image of a column has degree at most zero by
Lemma~\ref{lem:korderunit}. It is bar fixed,
so its entries are integers, given exactly by
\eqref{eq:korderthrough0} on the initial tensor.
In particular every such image belongs to the
two-sided ideal of the leading algebra generated
by the elements in $W_F$, by the second identity
of~\eqref{eq:korderthrough0}.

For $w$ as in the hypothesis write
$w=p\cdot k\cdot q$ with $k\in W_F$ of value
$e$. We can assume $p,q^{-1}\in W^F$. Absorb the
right parabolic part of $p$ and the left parabolic
part of $q$ into $k$. Length still adds, and
the enlarged factor has value $e$ by P4 applied
to both inclusions of factors. In the corresponding
initial product $T_p C_k T_q$ the coefficient of
$C_w$ is one and all other terms are strictly
lower in Bruhat order, by the subword criterion.
Its constant coordinate vector on the level thus
has the same triangular property. The maps are
jointly surjective on the integral constant
lattices by induction on length. This proves the
ideal generation.

Since the matrices are constant, the maps
intertwine every coefficient operator. Opposite
coefficient operators commute on the source by
Lemma~\ref{lem:doublefree}, proving {\rm(H4)}
on the target. The argument of
\cite[Proposition~4.9]{SeriesII} applies on this level alone. In particular $w$
is two-sided equivalent to its indicated factor
by the equal-value comparison. In finite rank there are
only finitely many possible factors. No other step here
uses finite rank.
\end{proof}

\subsection{An unconditional lower bound from factors}\label{sub:finitegram}

We return to the intrinsic maximum $m_L$ of~\eqref{eq:Gmax}.
For positive integral weights the ideal support statement
and the factor inequality below occur in
\cite[round~18, finite sources, \S\S1--5, (1.1)--(1.2), and \S9, (9.1)]{TangArchive}.
See also the companion note on bounded sources, \S\S1--5,
for possibly infinite parabolics. We prove a coefficient
estimate for spherical factors, including the coefficient
at the upper bound, by projecting the unit of the finite
algebra.
For a finite standard parabolic $W_F$ write $a_F$
for its intrinsic function. In the following
argument $L$ may be any ordered nonnegative weight.
For a fixed output $z$ when the existence of the
maximum defining $\ba_L(z)$ is not assumed, a bound
$\ba_L(z)\ge b$ means that some structure constant
at $z$ has degree at least $b$.

\begin{theorem}\label{th:finlower}
For every $w\in W$ one has
\begin{equation}\label{eq:finlower}
                        \ba_L(w)\ge m_L(w).
\end{equation}
More precisely, let $p,q^{-1}\in W^F$, $k\in W_F$
and $e=a_F(k)$. The coefficient of $C_z$ in
$T_p C_k T_q$ has degree at most $\ba_L(z)-e$
whenever $b=\ba_L(z)$ exists. If $\mathcal D_{F,e}$ is
the set of distinguished indices of intrinsic value $e$
in $W_F$, then
\[
 \begin{aligned}
 [v^{b-e}][C_z](T_p C_k T_q)
   &=\sum_{j\in\mathcal D_{F,e}} n_j[v^b]h_{p k,j q,z}\\
   &=\sum_{j\in\mathcal D_{F,e}} n_j[v^b]h_{p j,k q,z}.
 \end{aligned}
\]
In particular equality requires a structure constant of
degree $b$ at $z$ with first input $pk$, and one with
second input $kq$. Moreover, if $C_z$ occurs with nonzero
coefficient in an element of $\HH_L C_k\HH_L$, then
$\ba_L(z)\ge e$.
\end{theorem}
\begin{proof}
Use the involution $*$ fixing the coefficients,
and the bilinear form $(x,y)=\tau(x^*y)$ over
the fraction field of $A_L$. The finite ideal
\[
              V=\langle C_j:j\in W_F,\ a_F(j)\ge e\rangle
\]
has Gram matrix of degree at most zero with
constant matrix the identity, by the strictly
negative triangular changes from the orthonormal
standard basis. Its orthogonal complement in the
finite algebra is a two-sided ideal, since the
adjoints of left and right multiplication by $x$
are the corresponding multiplications by $x^*$.
Consequently the orthogonal projection of $1$
onto $V$ is the unit $h$ of $V$. The inverse
Gram matrix has entries of nonpositive degree.
The column to which it is applied has entries
$\tau(C_j)$ of degree at most $-a_F(j)$ by finite
P1. Thus
\begin{equation}\label{eq:fingramunit}
 h=\sum_{j\in W_F,\ a_F(j)\ge e} h_j C_j,\qquad
             \deg h_j\le-e.
\end{equation}
Degrees of fractions are differences of degrees,
and taking constant term on the nonpositive part
means taking the residue. The inverse Gram matrix
also has residue identity. It follows that the
residue of $v^e h_j$ is $n_j$ on $\mathcal D_{F,e}$
and zero elsewhere, by the finite trace formula.
We use the identity in the full algebra
\begin{equation}\label{eq:finestimate}
      T_p C_k T_q=\sum_j h_j (T_p C_k)(C_j T_q).
\end{equation}
Both parenthesized expressions have canonical
degree at most zero, with constant coordinates
only at $p k$ and $j q$, respectively. Indeed
lengths add on every standard term from $W_F$.
Only those two constant coordinates can contribute at
degree $b-e$. This proves the bound and the first sum.
For the second sum use $(T_p h)(C_k T_q)$ in place of
$(T_p C_k)(h T_q)$.

For the assertion about the ideal, suppose no structure
constant at $z$ has degree at least $e$. Each coefficient
$[C_z](T_p C_j T_q)$ for $a_F(j)\ge e$ and shortest
$p,q^{-1}$ has strictly negative degree by
\eqref{eq:finestimate}, since each expansion is finite.
We prove it vanishes by induction on $\ell(p)+\ell(q)$.
Applying bar to the product changes it only by a sum
of products of the same kind with shorter outside
representatives. Indeed expand $\overline{T_p}$ and
$\overline{T_q}$ and move their parabolic end parts
into the middle, which remains in the finite ideal
spanned by the $C_j$ of intrinsic value at least $e$.
By induction the coefficient is bar fixed, hence zero.
These products span the ambient ideal generated by that
finite ideal, which contains $\HH_L C_k\HH_L$. This
proves the support assertion.

For a reduced factorization $w=p\cdot k\cdot q$
start with arbitrary outside words. Absorb the
right parabolic part of $p$ and the left parabolic
part of $q$ into $k$ so that the required minimality
holds. Length still adds, and $a_F(k)$ cannot
decrease, by finite P4 and the simple-step
comparisons. At the output $w$ the coefficient
on the left of~\eqref{eq:finestimate} is one by
triangularity. Thus at least one of the finitely
many structure constants on the right has degree
at least $e$ even if the full set of degrees has
no specified maximum. This proves~\eqref{eq:finlower}.
\end{proof}

\begin{example}\label{ex:finlower}
For $m_{st}=4$ and $0<L(s)<L(t)$, write
$L(s)=a$, $L(t)=b$. Every reduced word containing
$tst$ gives the bound $2b-a$ at its own output.
A word containing $tsts$ gives the stronger bound
$2(a+b)$. Neither estimate requires a condition
on the other edges of the Coxeter diagram.
\end{example}

\subsection{A finite length test for P2}\label{sub:korderp2}

At the weight of Theorem~\ref{th:korderfactor},
for a spherical $F$ and $k\in W_F$ write $d_R(k)$
and $d_L(k)$ for the distinguished members of the
finite right and left cells of $k$. In particular
$d_R(k^{-1})=d_L(k)$. Use a positive integral weight function $B$ on $W$ to
measure length, independently of the Hecke parameters.
In particular one may take $B=\ell$.

The norm and projection argument in the proof goes back
to Tang's treatment of amalgams of finite parabolics
\cite[round~5, \S\S11--13, especially (12.6)--(12.8) and
(13.1)--(13.2)]{TangArchive}. Here a weighted length
inequality in a spherical factor supplies the estimate
obtained there by counting syllables.

\begin{theorem}\label{th:korderp2}
Assume {\rm(T)} and fix a value $e$. Suppose
every $z$ of value $e$ with $z\sim_R z^{-1}$
has a decomposition
\begin{equation}\label{eq:korderlength}
 \begin{gathered}
 z=p\cdot k\cdot q,\qquad k\in W_F,\quad
 W_F\text{ finite},\quad p,q^{-1}\in W^F,\quad
 \ba(k)=e,\\
                B(d_R(k))+B(d_L(k))\le 2B(k).
 \end{gathered}
\end{equation}
Suppose also that the finite factor hypothesis
of Theorem~\ref{th:korderfactor} holds on this
level. Then P2 holds on the level. In particular
if every element has a finite factor of its value,
it suffices to check the last inequality for all
elements of all finite standard parabolics. One
then has {\rm(H1)--(H4)}.
\end{theorem}
\begin{proof}
Use Theorem~\ref{th:korderfactor}. A row is now
both a right cell and a right multiplication
component of $J[e]$. For a row $D$ consider the
pairs
\[
       (p,d),\qquad p\in W^F,\quad d\text{ distinguished
       in }W_F,\quad \ba(d)=e,\quad p d\in D
\]
over all spherical $F$. All assertions about these
pairs are made in the ambient group unless qualified.

For $z\in D\cap D^{-1}$ as in~\eqref{eq:korderlength},
both $(p,d_R(k))$ and $(q^{-1},d_L(k))$ are such
pairs. Indeed $p k$ and $q^{-1}k^{-1}$ have value
$e$ by P4, so they are in $D$ by the equal-value
property applied on the right to $z,z^{-1}$.
Right equivalences in $W_F$ lift after multiplication
on the left by $p\in W^F$. To see this, filter the
right $\HH_F$-module by length of the shortest coset
representative. On its section for $p$ the image of
$C_{p k}$ is $T_p C_k$. This follows from the
triangular bar construction since $\overline{T_p}$
differs from $T_p$ by shorter cosets. Thus every
right arrow in the parabolic lifts with the same
coefficient. Apply this also to $q^{-1}$.

The \emph{corner} $D\cap D^{-1}$ is nonempty. For
$x\in D$ the product $t_x t_x^*$ has trace one by
\eqref{eq:weakorth}, and its support is in this
intersection by (H2). Thus at least one pair exists. Choose a pair $(p,d)$ minimizing
\[
                        r=2B(p)+B(d).
\]
Every $z\in D\cap D^{-1}$ satisfies $B(z)\ge r$.
Indeed the two pairs supplied by
\eqref{eq:korderlength} have the sum of their
costs at most $2B(z)$.

Put $u=t_{p d}$. The two identities
\begin{equation}\label{eq:kordercorner}
 u(n_dt_d)=u,\qquad
 [v^0](T_p c_d T_{p^{-1}})=n_d u u^*
\end{equation}
use the finite sign $n_d$. For the first, take
degree $e$ in $(T_p c_d)c_j=T_p(c_d c_j)$ for a
finite distinguished $j$ of value $e$. By minimality
of $p$ and the finite selector property this gives
$u(n_jt_j)=\delta_{dj}u$. Inverting gives
$(n_jt_j)u^*=\delta_{dj}u^*$. The same computation
with $j$ in place of $d$ gives
$(n_jt_j)\widetilde t_{j p^{-1}}
       =\widetilde t_{j p^{-1}}$.
Now use~\eqref{eq:korderthrough0} and
$f_F=\sum_j n_jt_j$ to obtain the second identity.

The nonzero product $u u^*$ is supported on
$D\cap D^{-1}$. Every term of $T_p C_d T_{p^{-1}}$
has $B$-weight at most $r$, with equality possible
only on the single index $p d p^{-1}$ if this
expression is reduced. Its coefficient is then
one. In fact each index comes from a reduced
subword of the indicated expression, and $B$ is
strictly positive on every letter. This also
holds in canonical coordinates by triangularity.
The lower bound just proved forces
\[
              u u^*=n_d t_{p d p^{-1}},\qquad
                       \|u u^*\|^2=1.
\]
By cyclicity $\|u^*u\|^2=1$ and
$\langle u^*u,n_dt_d\rangle=1$ by~\eqref{eq:kordercorner}.
Therefore $u^*u=n_dt_d$ and $u u^*$ is an idempotent.

Left multiplication by $u u^*$ is a self-adjoint
integral projection. For a basis vector the squared
norm of its image equals the corresponding diagonal
entry and lies between zero and one. Integrality makes
it zero or one. Orthogonal decomposition then shows
that the vector is killed or fixed, so the projection
is diagonal. It vanishes outside $D$, by cyclic
support. It fixes $u$ and commutes with all right
multiplications, so its diagonal is one throughout
the connected row $D$. For $z\in D$ we now have
\[
       \tau_J(t_z)=\tau_J(u u^*t_z)
                        =n_d\delta_{z,p d p^{-1}} .
\]
Thus the only distinguished index in $D$ is
$d'=pdp^{-1}$, an involution with $n_{d'}=n_d$.
For arbitrary $x,y$ on this level, cyclicity and
\eqref{eq:weakorth} give
\[
 n_d[t_{d'}](t_y t_x^*)=\tau_J(t_x^*u u^*t_y)
                       ={\bf1}_{y\in D}\delta_{xy}.
\]
This is P2 on the row. Repeating the argument on
all rows gives P2 on the specified level, with no
ambient selector assumed.
\end{proof}

\begin{corollary}\label{cor:korderp2small}
Suppose each finite standard parabolic is a
product of factors of rank at most two and factors
of type $A_3$. If {\rm(T)} holds and every element
has a finite parabolic factor of its own value,
then {\rm(H1)--(H4)} hold, also at zero parameters.
\end{corollary}
\begin{proof}
First take positive parameters and $B=\ell$.
The finite test in~\eqref{eq:korderlength} is
additive on direct products. In rank one it
is immediate. In an equal-parameter dihedral
factor the cells of $1$ and the longest element
are singletons and the remaining distinguished
indices have length one. In the unequal case
write $L(s)<L(t)$. Besides the four singleton
two-sided cells, the middle two-sided cell has
right cells according to the first letter and
left cells according to the last. Their respective
distinguished indices are $t$ and $sts$ for the
letters $t$ and $s$. This is the dihedral description
of \cite[Table~1]{Guilhot}, with the distinguished
indices also seen from
$\tau(C_t)=v^{-L(t)}$ and
$\tau(C_{sts})=v^{-L(t)}(1+v^{-2L(s)})$.
The only middle word of length one is $t$, and
a word of length two uses both letters. All longer
words satisfy the test immediately.

In type $A_3$ use the insertion description in
Section~\ref{sub:properties}. Equal tableaux in
the three nonsingleton shapes $(3,1),(2,2),(2,1,1)$
give distinguished lengths $(1,1,1),(2,4),(3,3,5)$,
respectively. In shape $(2,2)$ both unequal pairs
have length three.
In shape $(2,1,1)$ a permutation of length at
most three must be $3214$ or $1432$, since its
decreasing subsequence of size three already uses
three inversions. The only member with distinguished
length five on both sides is that distinguished
involution itself. This proves the inequality also
in this type.

For zero coordinates use Section~\ref{sub:zero}.
The positive system inherits {\rm(T)} by
\eqref{eq:zero}. A reduced expression in the
original system projects to a reduced expression
in the positive system by retaining the positive
letters, each conjugated by the product of the
preceding zero letters. Thus a finite parabolic
factor of the same value projects to such a
factor in the positive system, by~\eqref{eq:zero}.
It belongs to the translate under the preceding
zero letters of the positive system of that finite
parabolic. This is a standard parabolic of the
positive system. Each irreducible factor with all
parameters zero disappears and each positive one
is unchanged. A factor with both sorts of letters
is dihedral of exponent $2m$ and gives one of
exponent $m$ by the matrix rule of
Section~\ref{sub:zero}. The requisite
finite test therefore holds on every parabolic
needed for the factorizations. The proofs of
Theorems~\ref{th:korderfactor} and~\ref{th:korderp2}
apply directly even if the positive system has
infinite rank. Only the count of cells there uses
finitely many spherical subsets, and the minimum
in the second proof is a minimum of nonnegative
integers. Transfer back by~\eqref{eq:zero}.
Sign changes give the signed version.
\end{proof}

\begin{proposition}[Type $A$ length tests]\label{prop:korderA}
At positive parameters in a symmetric group the
last inequality of~\eqref{eq:korderlength} with
$B=\ell$ holds for every permutation whose
insertion shape is a hook or has at most two
rows. It also holds for shape $(2,2,1)$. Thus
type $A_4$ can be included in
Corollary~\ref{cor:korderp2small}.
\end{proposition}
\begin{proof}
Write $P,Q$ for the insertion and recording
tableaux of $w\in\mathfrak S_n$ and $d(T)$
for the involution with both tableaux $T$.
By Section~\ref{sub:properties} the desired
inequality is
\[
                 \ell(d(P))+\ell(d(Q))\le2\ell(w).
\]
We use the first row and column lengths as
the longest increasing and decreasing subsequence
lengths, respectively \cite{Schensted}.

\smallskip
\noindent\emph{Two rows.}
There is no decreasing triple. Each bump from
the first row matches the position $b$ of the
incoming value $y$ with the earlier position $x$
of the displaced value $a$. Thus $x<b$ and
$y<a$. The $b$'s form the second row of $Q$
and the $a$'s that of $P$. No position occurs
twice in these pairs, since displacing a letter
that had itself displaced one gives a decreasing
triple. The same holds for the values.

For a two-row tableau $T$ let $m(T)$ be the
minimum total distance in a matching of every
second-row entry to a distinct smaller first-row
entry. Then $\ell(d(T))=m(T)$. Indeed the
transpositions of a decreasing-triple-free
involution have no nested intervals and contain
no fixed point in their interiors. Its right
endpoints are exactly the second row of $T$.
When a right endpoint is read it displaces its
mate's value, which is the smallest right endpoint
still waiting. The other steps append. The
matching has minimum total distance. Scanning
the right endpoints in order, one may always
take the largest available smaller entry by
an exchange. In the transposition matching any
larger available choice is already used later,
since an unused one would be an interior fixed
point. Exchanging overlapping pairs preserves
this property and the total distance. Now apply the displacement identity for permutations
without a decreasing triple
\cite[Theorems~1.1 and 1.4]{PetersenTenner}.
This proves the formula for
the involution, and for $w$ gives
\[
 \begin{aligned}
  2\ell(w)&=\sum_i |w(i)-i|
      \ \ge\ \sum_{\rm bumps}\big((a-x)+(b-y)\big)\\
          &=\sum_{\rm bumps}\big((b-x)+(a-y)\big)
      \ \ge\ m(Q)+m(P).
 \end{aligned}
\]

\smallskip
\noindent\emph{Hooks.}
Suppose the shape is $(n-k,1^k)$, $k\ge1$.
For a descent set $D=\{a_1<\cdots<a_k\}$ put
\[
        g(D)=\sum_{j=1}^{k-1}\min(j,k-j)
                                  (a_{j+1}-a_j-1).
\]
The descents of $w$ determine $Q$ here. Its
first column below the top consists of the
$a_j+1$, since a smaller consecutive input
forces the next box into a lower row and a larger
one ends weakly higher, by comparing the two
insertion paths. Inversion gives the same rule
for $P$. The involution of the hook tableau with
descent set $D$ interchanges the pairs
\[
             (a_i,\ a_{k+1-i}+1),\qquad
                        1\le i\le\lfloor(k+1)/2\rfloor ,
\]
fixing all other entries. Indeed these nested
transpositions have descent set $D$. Their
endpoints, with a central fixed point if $k$
is even, give a decreasing subsequence of length
$k+1$. The fixed points, with one innermost
endpoint if $k$ is odd, give an increasing one
of length $n-k$. These two lengths force the
hook shape. Counting inversions from the outer
transpositions inwards gives the length
\[
   \sum_i\big(2(a_{k+1-i}-a_i)+1\big)
                        =\binom{k+1}{2}+2g(D).
\]

Choose a decreasing subsequence of length $k+1$
in $w$. Its complement is increasing, since an
increasing subsequence of length $n-k$ meets
it in exactly one position. For a point of the
complement let $h$ count the chosen positions to
its left and $t$ the chosen values larger than
its value. It contributes $k+1-|h-t|$ inversions
with the chosen subsequence. Equality $h=t$ is
impossible since the point could then be inserted
in that subsequence.

Between each two successive chosen positions there
is exactly one descent, accounting for all $k$
descents. The gap between the $h$-th and $(h+1)$-st
chosen positions therefore contributes one unit
of gap length for each intervening point to
$g(\operatorname{Des} w)$ before weighting.
If $h<t$, the descent is at the left end of this
gap. The intervening point then has weight
$\min(h,k-h)\le h$. If $h>t$ the descent is
at the right end and the weight is
$\min(h-1,k+1-h)\le k+1-h$. Indeed, in each
gap the complement is increasing, and each point
lies below both bounding values or above both
of them, so all lie on the same side. Points
outside the chosen positions have weight zero
when they precede the first or follow the last
one. For the inverse permutation the two counts
are $k+1-t$ and $k+1-h$. Hence the two weights
of each point sum to at most $k+1-|h-t|$.
Adding the inversions within the decreasing
subsequence yields
\[
 \ell(w)\ge\binom{k+1}{2}+g(\operatorname{Des}w)
                             +g(\operatorname{Des}w^{-1}),
\]
as required.

\smallskip
\noindent\emph{The remaining shape in $\mathfrak S_5$.}
For $(2,2,1)$ list tableaux by their successive
rows, in the order
\[
  13/24/5,\quad14/25/3,\quad12/34/5,\quad
  13/25/4,\quad12/35/4 .
\]
Removing the recorded boxes in reverse order
and counting inversions gives the following
matrix with indices $P,Q$.
\[
 \begin{pmatrix}
 4&6&5&7&6\\
 6&4&7&5&6\\
 5&7&6&8&7\\
 7&5&8&6&7\\
 6&6&7&7&8
 \end{pmatrix}
\]
Every entry is at least the average of its two
diagonal entries.
\end{proof}

\begin{example}\label{ex:korderA}
The finite length test has a restriction even
in type $A$. The permutation $365214$ has
length ten and tableaux $14/25/3/6$ and
$12/36/4/5$. The two involutions $632541$
and $564312$ have lengths eleven and thirteen.
Thus $11+13>2\cdot10$, so the last inequality of
\eqref{eq:korderlength} fails here for $B=\ell$.
\end{example}

\subsection{Shortest corners and spherical subgroups of types
\texorpdfstring{$B_3,H_3,D_4$}{B3, H3, D4}}\label{sub:corners}

The length test has a geometric alternative. It uses
only products through elements strictly longer than the
chosen spherical factor.

\begin{lemma}\label{lem:cornershortest}
In Theorem~\ref{th:korderp2} take $B=\ell$. It suffices
to impose the factorization condition on an element
$z$ of minimum length in each corner $D\cap D^{-1}$.
For $z=p\cdot k\cdot q$ as in~\eqref{eq:korderlength},
after inverting $z$ if necessary so that $\ell(p)\le\ell(q)$,
one may replace the inequality there by the condition
\begin{equation}\label{eq:cornerlonger}
 p\cdot x\cdot p^{-1}\ \text{is reduced whenever }\
       x\in W_F,\quad \ell(x)>\ell(k).
\end{equation}
\end{lemma}

\begin{proof}
Write $n=\ell(z)$. As in Theorem~\ref{th:korderp2},
both $(p,d_R(k))$ and $(q^{-1},d_L(k))$ are pairs for
$D$. If the length inequality holds, at least one pair
has cost at most $n$. Apply~\eqref{eq:kordercorner}
to this pair. The product is nonzero and supported in
the corner, so the only possible term is the leading
one of length $n$.

In the other case take $d=d_R(k)$ and consider the
standard expansion of $T_p C_d T_{p^{-1}}$. A term
from $T_x$ with $\ell(x)\le\ell(k)$ has length at most
$2\ell(p)+\ell(k)\le n$. Equality requires the whole
expression to be reduced. For $\ell(x)>\ell(k)$
the expression is reduced by~\eqref{eq:cornerlonger}.
Consequently among terms of length at least $n$ the
only possible contribution of nonnegative degree
comes from the reduced expression $p d p^{-1}$, with
coefficient one. Triangular change to the canonical
basis preserves this assertion. By~\eqref{eq:kordercorner}
the constant term on the section is nonzero and
supported in the corner. Thus it is a single basis
element. In both cases the integral projection argument
in Theorem~\ref{th:korderp2} proves P2 on the row.
\end{proof}

For spherical $F$ write $P_F$ for orthogonal projection
onto its simple span, with Euclidean norm $\|\ \|$.
The ambient form need not be positive definite. The
restriction to this span is positive definite, so the
projection is well defined even for a degenerate
ambient form. A root is \emph{external} to $F$ if it
has a nonzero simple coordinate outside $F$. We say
that $p$ inverts $\beta>0$ if $p\beta<0$, that is,
$\beta\in\operatorname{Inv}(p^{-1})$.
Let $C$ be the nonnegative span of these simple roots,
and let $N$ be its polar cone, given by
$(u,\alpha_i)\le0$ for all $i\in F$. Use Moreau's orthogonal decomposition $u=u_C+u_N$
from Section~\ref{sec:pre} on this span.

\begin{lemma}\label{lem:cornerprojection}
Suppose $p$ sends all simple roots of $F$ to positive
roots and inverts a positive root $\beta$ outside $F$.
Then $u=P_F\beta$ satisfies $\|u_C\|<1$.
If $xN\subseteq C$ for $x\in W_F$ and $p$ also
inverts $x\beta$, then $\|P_F\beta\|^2<2$.

If $\|P_F\alpha_h\|^2\ge M$ for every $h\notin F$,
where $M\ge1$, then every positive root $\beta$ outside
$F$ satisfies $\|P_F\beta\|^2\ge M$.
\end{lemma}

\begin{proof}
Let $J$ be the support of $u_C$ in the simple roots.
Orthogonality gives $P_J\beta=u_C$, since $u_N$ pairs
nonpositively with each of these roots. Put
$H=\beta-u_C$ and suppose $(H,H)\le0$. Set
$R=\langle W_J,s_\beta\rangle$. Every translate of
$H$ under $R$ has the form $c\beta+z$ with $c>0$ and
$z$ in the simple span of $J$. In fact $W_J$ keeps
$c$ and $s_\beta$ changes it to $c'$ with
$cc'=(z,z)-(H,H)>0$. Equality is impossible since
$z=0$ would give positive norm. Choose $p'$ shortest
in $pR$, so $p=p'g$ with $g\in R$. Then $p'\gamma>0$
for every positive root $\gamma$ with $s_\gamma\in R$,
since $p's_\gamma\in pR$ and the reflection length
criterion applies. In particular it preserves the signs
of $g\beta$ and $g\alpha_i$ for $i\in J$, whose
reflections still belong to $R$. Thus $g$ and $p$
have the same signs on $\beta$ and the simple roots
of $J$. It follows that $gH$ has
all coordinates nonpositive, contradicting its positive
outside coordinate. Hence $\|u_C\|^2<1$.

For the second assertion $P_F(x\beta)=xu$. Since
$xu_N\in C$ we have
\[
 \|u_N\|^2=(xu,xu_N)\le ((xu)_C,xu_N)
                    \le\|(xu)_C\|\|u_N\|.
\]
The first assertion applied to $x\beta$ gives
$\|u_N\|<1$, as required.

Finally every nonzero simple coordinate of a positive
root is at least one. A nonsimple positive root pairs
positively with some simple root. Reflecting there
preserves positivity and shortens the root reflection
by two. Indeed if $(\beta,\alpha_i)>0$ then
$s_\beta\alpha_i=\alpha_i-2(\beta,\alpha_i)\beta$
has a negative coordinate away from $i$. It is
negative and differs from $-\alpha_i$, so applying
$i$ on both sides of $s_\beta$ shortens at each step.
Reversing these steps builds the root by increasing
coordinates. Each new coordinate is at least one,
since a nonzero off-diagonal simple pairing has absolute
value at least $1/2$. The inverse Gram matrix on $F$
has nonnegative entries, as is seen by expanding
$(I-A)^{-1}$ for the symmetric nonnegative matrix $A$
of off-diagonal absolute pairings. Thus
$(1-P_F)\alpha_h$ for distinct outside letters pair
nonpositively. Their squared norms are at most $1-M$.
At least one occurs in $(1-P_F)\beta$ with coefficient
at least one, so $1-\|P_F\beta\|^2\le1-M$.
\end{proof}

Use the letters $t,u,s$ in this order on $B_3,H_3$,
with first exponent four or five, and second exponent
three. On $D_4$ take $t,u,w$ for the leaves and $s$
for the centre. Define
\[
       k_0(B_3)=6,\qquad k_0(H_3)=10,\qquad k_0(D_4)=9.
\]

\begin{lemma}\label{lem:cornerlonger}
Let $F$ be one of these three types.
If $\ell(x)>k_0(F)$ in $W_F$, then $xN\subseteq C$.
Consequently, if $\|P_F\alpha_h\|^2\ge2$ for every
$h\notin F$, there is no $p$ positive on the simple
roots of $F$ inverting both $\beta$ and $x\beta$
for a positive root $\beta$ outside $F$.
In that case $p\cdot x\cdot p^{-1}$ is reduced for
every $p\in W^F$.
\end{lemma}

\begin{proof}
First we show $xN\subseteq C$. In each type the
longest element acts by $-1$, so write $x=w_F y$.
Here $\ell(y)\le2$ for $B_3,D_4$ and $\ell(y)\le4$
for $H_3$. If $G$ is the simple Gram matrix, the
columns of $G^{-1}$ are the dual basis in simple
coordinates. We need $yG^{-1}$ entrywise nonnegative.
Lengthening $y$ on the left by $i$ decreases only
the $i$-th coordinate of each column, since
$y^{-1}\alpha_i$ is positive. Thus it suffices to
check the maximum lengths just given. Inversion
transposes the matrix. The inverse Gram matrices
in order $B_3,D_4,H_3$ are
\[
 \begin{pmatrix}3&2\sqrt2&\sqrt2\\2\sqrt2&4&2\\
                  \sqrt2&2&2\end{pmatrix},\qquad
 \begin{pmatrix}2&1&1&2\\1&2&1&2\\1&1&2&2\\2&2&2&4\end{pmatrix},
 \qquad
 \varphi^2\begin{pmatrix}3&2\varphi&\varphi\\
                   2\varphi&4&2\\\varphi&2&3-\varphi\end{pmatrix}
\]
with $\varphi=(1+\sqrt5)/2$. At length two we have
\[
 ijG^{-1}=G^{-1}-2E_{ii}-2E_{jj}-4c_{ij}E_{ij}
\]
for distinct letters and the usual matrix units. The first
two matrices therefore give nonnegative entries. In $H_3$
continue the same row operation twice, replacing row $i$
by its negative plus $\sum_{j\ne i}2c_{ij}R_j$ at each
left extension. At length four the least entry is zero.
Indeed $ts=st$ and $usu=sus$ leave, up to inversion,
$tutu,tuts,tusu,utus,utsu$. The minima of $yG^{-1}$, divided by
$\varphi^2$, are respectively
$1,2-\varphi,2-\varphi,0,\varphi-1$. This proves the inclusion.
Lemma~\ref{lem:cornerprojection} gives the root exclusion.
Finally if $p x p^{-1}$ is not length-additive, some
positive root inverted by $p$ is also sent negative
by $p x$, by the inversion criterion for the last
factor. It is external since $p\in W^F$, proving the
last assertion.
\end{proof}

We give the finite reduction for these three cutoffs.
Write $X\to Y$ if a simple multiplication on either
side of $C_X$ has nonzero coefficient at $C_Y$.
Then $\ba(Y)\ge\ba(X)$ by P4. If $i$ is a right
descent of $X$ and $j$ is in
$\mathcal R(Xi)\setminus\mathcal R(X)$ with
$L(j)\ge L(i)$, we may shorten from $X$ to $Xi$
without changing its value. Indeed $Xi\to X$,
and $X\to Xi$ by \eqref{eq:covercoef} with multiplier
$j$. The latter coefficient is the bar completion of
the nonnegative part of $v^{L(j)-L(i)}$ since $Xi$ is
a cover.
We also use this on the left.

\begin{lemma}\label{lem:cornerBshort}
In $B_3$ at any positive ordered weight, every
element of length less than six has a factor of
the same value in a proper standard parabolic.
\end{lemma}

\begin{proof}
Put $b=L(t)$ and $a=L(u)=L(s)$. At full support,
remove a left or right descent whenever the newly
exposed descent has at least its weight. This reduces
the assertion to a shorter word, since every factor
of the shortened word is still a factor of the original
one. To reproduce the reduction, extend a word on the right by $i$
when its $i$-th root column is positive. Negate that column and
add $2c_{ij}$ times the old column to each other column $j$.
Identify equal matrices. Through length five test the negative
columns of $X$ and $X^{-1}$ for the shortening criterion. Apart
from a deletion of $t$ with return multiplier $u$, deletions of
$s,u$ with return multipliers $u,s$ suffice. Up to inversion the
only words for which this leaves a case are, for $b>a$,
$X=tuts$, $Y=tusu$, $Z=tusut=sX=Yt$, where
both products increase length. For an exponent $g$
put $D(g)=v^g+v^{-g}$ if $g>0$, $D(0)=1$ and
$D(g)=0$ if $g<0$. The simple products give
\[
 \begin{aligned}
 C_s C_X&=C_Z-D(2a-b)C_{ts},\\
 C_Y C_t&=C_Z+D(b-2a)C_{ts}.
 \end{aligned}
\]
Indeed $C_X=C_{tut}C_s$ and $C_Y=C_t C_{usu}$.
In each product the only lower candidate is $ts$,
using the descent of the multiplier and the descents
on the opposite side. The coefficients of $T_{ts}$
in $C_X,C_Y$ are $v^{-a-b}-v^{a-b}$ and $v^{-2a}$,
respectively. This gives the displayed corrections.
Taking the trace of the second product gives
\[
      \tau(C_Z)=(1+v^{-2b})v^{-3a}
                         -D(b-2a)v^{-a-b}.
\]
If $a<b<2a$ the arrow $X\to ts$ gives
$\ba(X)=a+b$, since $ts$ is a factor. For $Y,Z$
the factor $usu$ gives $3a$ and the trace bound
$\ba(Z)\le\Delta(Z)=3a$ gives equality. If $b>2a$
we have $Y\to ts$, and for $X,Z$ the factor $tut$
has value $2b-a$ by the unequal dihedral rule,
equal to $\Delta(Z)$.

At $b=2a$ both $X,Y$ have arrows to $ts$.
Also $Z\to Zu\to Y$, the last arrow by right
multiplication by $C_s$. To see this, the coefficients
of $T_Y,T_{Yu}$ in $C_Z$ are $v^{-2a},v^{-3a}$
from the second product above. Thus
$p_{Y,Zu}=v^{-a}+v^{-3a}$ by multiplication by $C_u$,
since $Y$ is a cover of $Z$ and no correction is
needed there. The nonnegative part of $v^a p_{Y,Zu}$
is one, and any intervening coatom correction in
$C_{Zu}C_s$ has degree zero, hence contributes only
negative degrees at $T_Y$. This proves the last arrow,
so $Z$ also has the value of $ts$. This completes the induction.
\end{proof}

\begin{lemma}\label{lem:cornerHDshort}
In $H_3,D_4$ at a positive weight every element
of length less than $k_0(F)$ has a factor of the
same value in a proper standard parabolic.
\end{lemma}

\begin{proof}
All weights on each diagram are equal. Apply the
shortening criterion on both sides and induct on length.
To enumerate the residual words, extend a reduced
word $X$ by $i$ on the right when $X\alpha_i>0$.
At a terminal descent $i$ compare the negative
columns of $X$ and $Xi$. Retain $X$ only if no
new negative column appears at any descent, and
apply the same test to $X^{-1}$.
The remaining full-support words, up to inversion and
diagram symmetry, are $usutus$ in $H_3$ and $tusws$,
$tuswstu$, $tstuwst$ in $D_4$. Each contains a longest
factor of type $A_2$ and admits a path of simple arrows
back to such a factor. For instance in $H_3$ use
\[
       usutus\longrightarrow usututs
         \longrightarrow usututsu\longrightarrow usu .
\]
The first two arrows increase length and the last
has multiplier $s$. Its coefficient is one, since for
the common monomial $q$ one has
$p_{usu,usututsu}=q^{-5}+q^{-3}+q^{-1}$ and
\eqref{eq:Msimple} applies on the right.
For the enumeration, the same column update as in
Lemma~\ref{lem:cornerBshort} gives one remaining element among
the full supports in $H_3$. In $D_4$ there are six at length five
and four at length seven, with none at the other lengths below
nine. For each of the three representatives compute the simple
arrows by~\eqref{eq:Msimple}, starting from the representative
and adding the outputs of all left and right simple products.
Within respectively two, four and six steps this reaches
$sws,tst,tst$. More explicitly, the first two paths increase to
$stusws$ and $stuswstus$ respectively, then descend to $sws$
by left multiplication by $C_w$ and to $tstuws,tst$ by
successive left and right multiplications by $C_t$. In these
three descents the coefficient $p_{Y,X}$ is $q^{-3}+q^{-1}$. The last
path appends $u$ and takes consecutive covers with right
multipliers $s,w,s,t,s$, reaching $tst$. P4
in the two directions gives equality of values.
\end{proof}

\subsection{A row of the induced module}\label{sub:smallrow}

For this calculation alone label the three generators
of $B_3$ by $0,1,2$ in place of $t,u,s$, respectively.
Set $K=\{0,1,2\}$, $m_{01}=4$, $m_{12}=3$,
$m_{02}=2$, and $L(0)=b$, $L(1)=L(2)=a$. Concatenate
digits for words and write $\varnothing$ for the empty
word. In this subsection $u$ denotes the element
$121012$. Put $A=v^a$, $B=v^b$,
$D=A/B+B/A$, $F=A^2/B+B/A^2$. Let $m$ be the class
of $C_u$ in the right cell module $M$ of $u$ in $W_K$.
For a vector in that module take degrees in its cell
basis. We write $T_l$ for the standard generator labelled
by the digit $l$. Let $J=\{1,2\}$ and $w_J=121$.
Use the eight shortest representatives for
$W_J\backslash W_K$ in the order
\[
 (x_0,\ldots,x_7)=(\varnothing,0,01,010,012,0102,01021,010210).
\]
For indices $l$ belonging to the cell write $m_l$ for
the class of $c_l=C_{w_J x_l}$ in $M$. Thus $m=m_4$.

\begin{lemma}\label{lem:smallrow}
For $0<b<2a$ the indices of the right cell of $u$
are $\{3,4,5\}$ if $b<a$, $\{3,4,5,6\}$ if $b=a$,
and $\{4\}$ if $b>a$. One has
\begin{equation}\label{eq:rowpeak}
       \max_{k\in W_K}\deg(mT_k)=4a-|b-a|=:\rho .
\end{equation}
When $b=a$ one has $[v^{4a}](mT_u)=m_6$ and
$\tau(c_6)=v^{-8a}+v^{-4a}$. For $b\le a$ the analogous
maximum on $m_3$ is at most $4a$, as is the maximum
on $m_6$ at $b=a$.
\end{lemma}
\begin{proof}
For all eight indices put $c_l=C_{w_J x_l}$ and
$q_l=C_{w_J}T_{x_l}$. By Section~\ref{sub:parind} both
$(c_l)$ and $(q_l)$ are bases of $C_{w_J}\HH_K$.
In particular $c_4=C_u$. The increasing edges $x_l\to x_{l'}=x_l s$
among the representatives form two chains from $x_0$ to
$x_7$, with successive labels $010210$ and $012010$.
Thus $q_l T_s=q_{l'}$ along an edge, and
$q_{l'}T_s=q_l+(v^{L(s)}-v^{-L(s)})q_{l'}$ on reversing
it. On a missing label $T_s$ acts by $A$, since the
corresponding left factor is in $J$.

For the simple canonical generators write $C_{(s)}$ to
distinguish them from $c_l$. Put
\[
       \theta=D\,\mathbf 1_{b<a}+\mathbf 1_{b=a},
       \qquad \phi=D-\theta .
\]
The needed products are
\begin{align*}
 c_3&=q_0(C_{(0)}C_{(1)}C_{(0)}-D C_{(0)}),\\
 c_4&=q_0(C_{(0)}C_{(1)}C_{(2)}-C_{(0)}-F),\\
 c_5&=c_3C_{(2)}=c_4C_{(0)},\\
 c_5 C_{(1)}&=c_6+c_3+\theta c_4,\qquad
 c_6 C_{(0)}=c_7+\phi c_5 .
\end{align*}
The expressions on the right defining $c_3,c_4,c_5$
are bar fixed with leading terms $q_3,q_4,q_5$.
Subtracting $c_3+\theta c_4$ and $\phi c_5$ in the last
two products gives bar-fixed vectors with leading terms
$q_6$ and $q_7$. A computer calculation using the eight edge actions above gives
strictly negative degrees for every lower $q_l$-coefficient of
these five vectors when $0<b<2a$. One expands in $A,B$ for
$b<a$ and $b>a$ separately and collects with $B=A$ on the
wall. The last vector has coefficient $v^{L(x_l)-L(x_7)}$ at
$q_l$. Thus triangular uniqueness gives the formulas.
All other simple products on these five indices are
descent scalars. Thus their span is a right ideal in
$\HH_K$. The arrows $3\leftrightarrow5$, $4\to5$,
$5\to6$ and $6\to7$ are always present. The two
return arrows $5\to4$ and $6\to5$ occur exactly when
$\theta\ne0$ and $\phi\ne0$, respectively. This gives
the three stated cells. At $b=a$ the coefficient of
$q_0$ in $c_6$ is $A^{-5}+A^{-1}$. Every $q_l$ with
$l>0$ is supported in a nonidentity coset, so
$\tau(c_6)=(A^{-5}+A^{-1})\tau(C_{121})
          =v^{-8a}+v^{-4a}$.

Since $m T_1=m T_2=A m$, parabolic factorization adds
$3a$ to the maximum on the eight representatives.
For $b\le a$ the two chains give a largest degree
of $b$ on the representatives. In fact
$m T_0=m_5-B^{-1}m_4$, and the next two steps give
\[
 mT_{012}=-A^{-1}m_3+
  \begin{cases}
    B m_4& b<a,\\
    A m_6& b=a .
  \end{cases}
\]
The same calculation in the cell quotient gives
\[
  \bigl(\deg(mT_{x_l})\bigr)_{l=0}^7
       =(0,0,0,b,b,b,2b-a,b-a)\qquad(0<b\le a).
\] Since $u=121012$,
this also proves the assertion about $mT_u$. For $b>a$
one has $m T_0=-B^{-1}m$, so the largest degree on
the representatives is $2a-b$, at $012$.
This proves~\eqref{eq:rowpeak}.

For the second bound, when $b\le a$,
the same maximum on the row of $m_3$ is at most $4a$.
Indeed $0,1$ are descents there. For the representatives
$\varnothing,2,21,210,2101,21012$ modulo $W_{\{0,1\}}$
on the left the displayed products give degrees
$0,0,a-b,a-b,a-b,-b$. Add $2a+2b$.
At $b=a$, interchanging $m_4$ and $m_6$ preserves the
generator actions, so the bound for $m_6$ is also $4a$.
\end{proof}

\subsection{Attachments to a spherical triple}\label{sub:cornerattach}

The projection bound of Lemma~\ref{lem:cornerlonger}
does not cover all extensions of a spherical triple.
We treat the remaining possibilities. In two affine
extensions of $B_3$ the cost of a pair in a corner
plays a further role.

\begin{lemma}\label{lem:cornerexterior}
Suppose $F$ is of type $B_3$ or $H_3$ and no
$F\cup\{h\}$ with $h\notin F$ is spherical.
Use the notation of Lemma~\ref{lem:cornerlonger}.
Suppose a positive root $\beta$ outside $F$ satisfies
$\|P_F\beta\|^2<2$. Then its support outside $F$
is a single letter $h$. Put $M_h=\|P_F\alpha_h\|^2$
and denote the $h$-coordinate by $c$. Then
$1\le M_h<2$. 
If $M_h>1$ then either $\beta\in W_F\alpha_h$,
or $F$ has type $B_3$, $h$ is joined only to $s$
with exponent five and $\beta\in W_F h\alpha_s$.

\end{lemma}

\begin{proof}
Use the inverse matrices of Lemma~\ref{lem:cornerlonger}.
Each outside letter has at least one neighbour in
$F$ and $M_h\ge1$ by the Schur complement.
Write $c_h=(c_{hi})_{i\in F}$. Then
$M_h=c_h^{\mathsf t}G^{-1}c_h$.
No letter with $M_h\ge2$ can occur by the last argument of
Lemma~\ref{lem:cornerprojection}. We record the possibilities
from the quadratic form. Two nonzero entries cost at least two
in $H_3$. In $B_3$ the only pair of smaller cost is $t,s$ with
both exponents three, giving $M_h=(5+2\sqrt2)/4$. This follows
by inserting $1/2$ in the two positions and increasing either
entry to $1/\sqrt2$ for the next possible exponent. With a
single neighbour $i$ the value is
$(G^{-1})_{ii}\cos^2(\pi/m_{hi})$. Thus in $H_3$ the choices
are $t$ of exponent three and $s$ of exponent four, of values
$3\varphi^2/4$ and $(5+\sqrt5)/4$. In $B_3$ an edge at $t$
has exponent four or five and value $3/2$ or $3\varphi^2/4$.
One at $u$ has exponent three and value one. At $s$ the
exponent is any finite $m\ge4$ and the value is
$2\cos^2(\pi/m)$. For two distinct
remaining letters we have
\[
 (P_F\alpha_h,P_F\alpha_{h'})
      =c_h^{\mathsf t}G^{-1}c_{h'}\ge1/2 .
\]
Indeed every entry of the $H_3$ inverse matrix is at
least two. In $B_3$ a column $c_h$ of sum less than
$1/\sqrt2$ must be supported on $u$ alone, with value
$1/2$, since $M_h\ge1$. The $u$-row of $G^{-1}$ has
minimum two. If both sums are at least $1/\sqrt2$, the
least entry $\sqrt2$ of $G^{-1}$ suffices.
Hence their joint contribution to
$\big((1-P_F)\beta,(1-P_F)\beta\big)$ would be at
most $-1$, which proves the assertion on support.

For $M_h>1$ we have $c^2(M_h-1)<1$. Translate
$\beta$ by $W_F$ to $\gamma=c\alpha_h+z$ with
$P_F\gamma\in N$. Since $(\gamma,z)\le0$, we have $c(\gamma,\alpha_h)\ge1$.
If $c<\sqrt2$ the $h$-coordinate of $h\gamma$ is at
most $c-2/c<0$. Thus $\gamma=\alpha_h$.
Otherwise $1<M_h<3/2$. Two nonzero entries of $c_h$
give a value at least $(5+2\sqrt2)/4$. For a single
edge of exponent $m$ one has
$M_h=(G^{-1})_{ii}\cos^2(\pi/m)$ at its neighbour $i$.
Only the $B_3$ attachment at $s$ of exponent five lies
in the required interval. Here $M_h=\varphi^2/2$
gives $c<(\varphi^2/2-1)^{-1/2}<2$. The $h$-coordinate of $h\gamma$ is then
at most $c-2/c<1$. Unless $\gamma=\alpha_h$ it
must vanish, so $h\gamma$ is a positive root of $F$.
Its $s$-coordinate is $c/\varphi<2/\varphi$ and
is nonzero. For the roots of $B_3$ use the signed permutation
model with simple roots $e_1,(e_2-e_1)/\sqrt2,
(e_3-e_2)/\sqrt2$ for $t,u,s$ in this order.
This leaves only
$(e_3\pm e_i)/\sqrt2$ with $i=1,2$. Of these only
$\alpha_s$ pairs nonpositively with both $t,u$,
as required since $h$ commutes with them.
\end{proof}

\subsection{Long words in type \texorpdfstring{$H_3$}{H3}}\label{sub:cornerH}
\begin{lemma}\label{lem:cornerHext}
Under the hypothesis of Lemma~\ref{lem:cornerexterior}
in type $H_3$ the conclusion of
Lemma~\ref{lem:cornerlonger} holds for $\ell(x)>10$
even without the projection bound on outside letters.
\end{lemma}

\begin{proof}
Suppose $p$ inverts $\beta,x\beta$ with $\ell(x)>10$.
As in Lemma~\ref{lem:cornerlonger} we have
$\|P_F\beta\|^2<2$. Thus $\beta=g\alpha_h$ by
Lemma~\ref{lem:cornerexterior}. Write $i$ for the
neighbour of $h$ and $J=F\setminus\{i\}$.
The stabilizer of $\alpha_h$ in $W_F$ is $W_J$,
by the fundamental chamber description of the
stabilizer of $P_F\alpha_h$. Take $g$ shortest
modulo this subgroup on the right.

The inequality $\|(gP_F\alpha_h)_C\|<1$ implies
$\ell(g)\le2$ for $i=s$ and $\ell(g)\le4$ for $i=t$.
In the latter case equality forces $g=utut$.
To see the cutoff, extend shortest representatives on
the left. At each extension by $j$, the current vector
$v=gP_F\alpha_h$ pairs nonpositively with $\alpha_j$.
Once $(v,\xi)\ge1$ for a unit vector $\xi\in C$, take
the same witness if $(\xi,\alpha_j)\ge0$, and use
$j\xi\in C$ otherwise. Thus the exclusion persists.
Starting with $1$, adjoin a letter on the left whenever length
increases and no right descent lies in $J$. For $i=t$ this
leaves $1,t,ut,tut,sut,utut$. At the first excluded words
$tsut,sutut$ the pairings with $(\alpha_t+\alpha_s)/\sqrt2$
and $\alpha_s$ are respectively $\varphi/\sqrt2$ and
$\varphi^2/2$. For $i=s$ this leaves $1,s,us$, since at $tus$
the pairing with $\alpha_t$ is $\varphi/\sqrt2$. These values
follow by applying the simple reflections to
$-G^{-1}c_h$ in the simple basis.
Write $x\beta=g'\alpha_h$ with $g'$ shortest modulo
$W_J$ as well. The same bounds apply to $g'$ since
$p$ also inverts $x\beta$. Then $x=g'a g^{-1}$ with $a\in W_J$.
For $i=s$ this gives length at most $2+5+2=9$.
For $i=t$ the only possible length above ten is
eleven, with $g=g'=utut$ and $a=usu$. The product
$(ututu)s(ututu)$ shortens by changing both
alternating words to $tutut$ and commuting $s$
with $t$. This is a contradiction.
\end{proof}

\subsection{Affine extensions of type \texorpdfstring{$B_3$}{B3}}\label{sub:cornerB}
The next reduction identifies the two affine extensions
that can occur. In each case it also prescribes a suffix
of the minimal coset representative.

\begin{lemma}\leavevmode\label{lem:cornerBext}
For $F$ of type $B_3$ under the hypothesis of
Lemma~\ref{lem:cornerexterior}, put $d=w_Ft$ and
$x=w_Fts$. Let $p\in W^F$ and suppose a positive
root $\beta$ outside $F$ satisfies
\[
          p\beta<0,\qquad pd\beta>0,\qquad x\beta=\beta .
\]
Then $p$ has a reduced suffix $p_0$ on an affine
extension of $F$ by a letter $h$. In $\widetilde B_3$,
$h$ is joined only to $u$, with exponent three, and
$p_0=hutuh$. In $\widetilde C_3$, $h$ is joined only
to $s$, with exponent four, and $p_0=sutush$.
\end{lemma}

\begin{proof}
As $\ell(x)=7$ the cone inclusion in the proof of
Lemma~\ref{lem:cornerlonger} gives $\|P_F\beta\|^2<2$.
In the orthonormal coordinates just used the fixed space of $x$
consists of $(a,y,-y)$. We have $y>0$, since
$d\beta=s\beta$ and $p\alpha_s>0$. If $M_h>1$,
Lemma~\ref{lem:cornerexterior} gives the following
absolute coordinates up to permutation, with
$\lambda=\cos(\pi/m)$ for a single edge of exponent $m$.
\[
 \left(\tfrac12,\tfrac12,\tfrac12+\tfrac1{\sqrt2}\right),
 \qquad(\lambda,\lambda,\lambda),\qquad
 (0,0,\sqrt2\lambda),\qquad
 (0,1/\sqrt2,\varphi/\sqrt2).
\]
The last two triples cannot occur since two equal
nonzero absolute coordinates are needed. In the first
two, $(|a|+y)/\sqrt2\ge1$, contrary to the cone bound
in Lemma~\ref{lem:cornerprojection} applied to one
of $(e_2\pm e_1)/\sqrt2\in C$.

Thus $M_h=1$. Set $\delta=\alpha_h-P_F\alpha_h$,
a positive radical vector of the extension. In the
two affine types in the stated order, $-P_F\alpha_h$ is,
respectively, $(e_2+e_3)/\sqrt2$ and $e_3$. In
particular projecting any root of the extension
gives a root in the finite $B_3$ system. Indeed the
projection intertwines the simple reflections with
the reflections in their projected roots, since
$\delta$ is radical. The condition $(a,y,-y)$ with
$y>0$ forces the projection to be $-\alpha_s$.
Thus $\beta=c\delta-\alpha_s$. We have
$c\ge c_0$, where $c_0=1$ in $\widetilde B_3$ and
$c_0=\sqrt2$ in $\widetilde C_3$. In the latter case
all roots projecting to a long root
$(\pm e_i\pm e_j)/\sqrt2$ have $h$-coordinate in
$\sqrt2\Z$. This holds for the initial simple roots
of that length class, and reflection by $h$ changes
the coordinate by twice the pairing of the projection
with $e_3$.

The vector $\delta$ pairs nonpositively with every
ambient simple root, so $p\delta$ is nonnegative by
expanding along a reduced expression. Consequently
$p(c_0\delta-\alpha_s)<0$. Put $b_0=c_0\delta-\alpha_s$.
The roots inverted by $p_0$, in order along $p_0^{-1}$,
are
\[
 \begin{gathered}
 b_0-\sqrt2\alpha_t-2\alpha_u,\qquad
 b_0-\sqrt2\alpha_t-\alpha_u,\qquad
 \sqrt2 b_0-\alpha_t-\sqrt2\alpha_u,\qquad
 b_0-\alpha_u,\qquad b_0
 \end{gathered}
\]
with the extra first root
$\alpha_h=b_0/\sqrt2-\alpha_t-\sqrt2\alpha_u
                 -\alpha_s/\sqrt2$ in $\widetilde C_3$.
These identities follow by successive simple reflections.
All the roots are positive and all are inverted by $p$.
Hence $p$ ends in $p_0$ by the inversion criterion.
\end{proof}

\begin{lemma}\label{lem:cornerBsix}
In $B_3$ at a positive ordered weight, an element
$k$ of length six either has a proper parabolic
factor of the same value or has at least one of
$\ell(d_L(k)),\ell(d_R(k))$ at most seven, with
just the following exception.
\[
     L(t)=L(u)=L(s)=a,\quad k=usutus,\quad
     d_L(k)=d_R(k)=w_Ft,\qquad \ba(k)=4a .
\]
\end{lemma}

\begin{proof}
The equal-weight exception is the word in
\cite[Example~4.9]{ShiCounter}. Indeed
$sutusu=sustus=usutus$ by the commutation and
the three-term braid. We also need its distinguished
indices and the comparison at all unequal weights.

Write $b=L(t)$. The eight cosets in
Lemma~\ref{lem:smallrow} have length-generating
polynomial $(1+q)(1+q^2)(1+q^3)$ for their shortest
representatives. Multiplying by $(1+q)(1+q+q^2)$
for $W_{\{u,s\}}$ gives seven elements of length six.
Up to inversion they are
\[
         tutusu,\quad tutsut,\quad tusutu,\quad
                         tsutus,\quad usutus .
\]
Only the first and third have distinct inverses.
The second and third have one right descent each,
whereas length eight gives two descents on both
sides, by reversal with the longest element. Use constancy of the opposite descent set
in a one-sided cell. The fourth shortens on the
right by $s$ with return multiplier $u$, and the
first shortens by $u$ with return multiplier $t$
if $b\ge a$. Apply Lemma~\ref{lem:cornerBshort}
to the shortened words.

For $0<b<2a$ use the right cell calculation in
Lemma~\ref{lem:smallrow}. There $usutus$ is index
four and $(tutusu)^{-1}$ is index three. For $b<a$
their right cell has indices three, four and five,
all of length at most seven. For $a<b<2a$ the
right cell of index four is a singleton. For $b=a$
the cell also contains index six, namely $w_Ft$.
Its trace is $v^{-8a}+v^{-4a}$ by Lemma~\ref{lem:smallrow},
and index three has the longest factor on $t,u$
of value $4a$. P1 and P4 therefore identify the value
and the distinguished index. Inversion gives the other
side.

Finally at $b\ge2a$ the right product $C_{usutus} C_t$
has coefficient $D(b-2a)$ at $C_{usut}$, with $D$
as in Lemma~\ref{lem:cornerBshort}. Indeed the simple
recurrence gives $p_{usut,usutus}=v^{-2a}$, and
neither of the intervening elements $usutu,sutus$
has $t$ as a right descent. This gives the required
shortening to $usut$, which has length four.
\end{proof}

\subsection{Spherical rank at most three}\label{sub:cornerallthree}
\begin{theorem}\label{th:cornerallthree}
Suppose that every spherical subset has size at most
three. At any nonnegative ordered weight satisfying
{\rm(T)} and $\ba=m_L$, all of {\rm(H1)--(H4)} hold.
\end{theorem}

\begin{proof}
Take positive weights first. The factor hypothesis
of Theorem~\ref{th:korderfactor} holds on every level.
Thus {\rm(H4)} and the equal-value comparisons are
available before we establish P2. Fix a value $e$.
In a row $D$ at this value let $n$
be the minimum length in $D\cap D^{-1}$ and $r$
the least cost $2\ell(p)+\ell(d)$ of a pair of
Theorem~\ref{th:korderp2}. If $r\le n+1$, the
product in~\eqref{eq:kordercorner} for a least-cost
pair is a single basis vector in degree zero.
Indeed, at length $r-1$ a lower term of $C_d$ has
negative degree if no letter is omitted. In the
top word a loss of exactly one in length is possible
only by using a diagonal term $v^{L(i)}-v^{-L(i)}$
at a descent, with all other steps increasing length.
This has zero constant term. At length $r$ the only
possible coefficient is one, so the assertions persist
under triangular change to canonical coordinates.
The product is nonzero and supported in the corner,
proving the claim. The integral projection argument
of Theorem~\ref{th:korderp2} applies.

Suppose henceforth $r\ge n+2$. For any shortest $z$
in the corner take a factorization through a maximal
spherical parabolic, written $z=p\cdot k\cdot q$
as in Lemma~\ref{lem:cornershortest}. The two costs sum
to $2n+\ell(d_R(k))+\ell(d_L(k))-2\ell(k)$.
In particular
$\ell(d_R(k))+\ell(d_L(k))\ge2\ell(k)+4$.
If $k$ contains a proper parabolic factor of its
value, use that smaller parabolic and absorb the
outside ends again. The same cost inequality holds
for the resulting factor. Thus the rank-two and
$A_3$ tests and the short factor lemmas leave only
$H_3$ of length at least ten or
$B_3$ of length at least six. In the former case
Lemmas~\ref{lem:cornerHext} and~\ref{lem:cornershortest}
already prove P2 on the row. In $B_3$ the longest
element is a singleton cell. For any other $k$ the
two distinguished lengths are at most eight. Hence
the only remaining case, by Lemma~\ref{lem:cornerBsix},
has
\[
   k=usutus,\quad d=d_R(k)=d_L(k)=w_Ft,\quad
   \ell(p)=\ell(q),\quad r=n+2,\qquad e=4a
\]
on an equal-parameter $F$ of type $B_3$. We may
assume that every shortest index has such a
factorization.

We claim $\tau_J(t_z)=0$ for every shortest index.
The constant term of $T_p c_k T_q$ in the section
has leading term $t_z$ and all corrections are
shorter. It is supported in the corner, since
\eqref{eq:korderthrough0} gives
\[
                  [v^0](T_p c_k T_q)
                          =n_d t_{pk} t_{dq}.
\]
Indeed the finite selectors act on $t_{pk}$ on
the right as on $t_k$, by taking degree $e$ in
$(T_p c_k)c_j=T_p(c_k c_j)$ as in
\eqref{eq:kordercorner}. Only the selector at
$d_L(k)$ survives. The lifting argument in
Theorem~\ref{th:korderp2} gives $dq\in D^{-1}$.
Thus the constant term equals $t_z$. By
\eqref{eq:weakorth} its trace vanishes since
$pk=q^{-1}d$ would force $p=q^{-1}$ and $k=d$
by uniqueness of parabolic decomposition.

Now the constant term of $T_p c_d T_{p^{-1}}$
has trace $n_d$ by~\eqref{eq:kordercorner} and
\eqref{eq:weakorth}. It has no term of length
$r-1$ by the first paragraph. It must have a
term of length $r$ by the preceding trace
calculation. Hence $p\cdot d\cdot p^{-1}$ is
reduced. Its only possible corrections are of
length $r-2$. In computing these we can remove
the covers $w_Ftu,w_Fut$ from the standard expansion
of $C_d$ by subtracting negative-degree multiples
of their canonical elements. Indeed these two covers
have value $e$ by the reverse simple arrows to the
covers, using the descent $t$ on the right and left
respectively. Thus~\eqref{eq:korderthrough} shows
that the subtractions do not change the constant
term on the section.

The only cover still present is $x=w_Fts$, by
Bruhat reversal. A term of length $r-2$ with
nonzero constant coefficient requires omitting
one letter at a descent in $T_p T_x T_{p^{-1}}$.
Indeed the top product is reduced, and a lower
term of length at most $r-2$ starts with negative
degree and can reach that length only without a loss.
The omitted letter must be in $p^{-1}$, since $px$
is reduced. The resulting reduced subword represents
$p x s_\beta p^{-1}$ for a positive root $\beta$
inverted by $p$. This index must be self-inverse.
Indeed the greatest element represented by a subword
is obtained by retaining the current element at each
descent, by Bruhat lifting. Its length is at most
$r-2$ since the word of length $r-1$ is nonreduced.
Thus it is the unique subword index of length $r-2$.
Reversing the word gives the same set of subword
indices since $x=x^{-1}$. We conclude that $x$
commutes with $s_\beta$. The root $\beta$ is external
and $x$ fixes its outside coordinates, so
$x\beta=\beta$. Also $pd\beta>0$ since
$p\cdot d\cdot p^{-1}$ is reduced.

Write $p=p'\cdot p_0$ by Lemma~\ref{lem:cornerBext}.
Since $d=utusutus$, the product $p_0d$ has a prefix
$d'=w_{F'}t$ of length eight. In $\widetilde B_3$
we take $F'=\{t,u,h\}$ and $d'=hutuhutu$.
In $\widetilde C_3$ commute $h$ past $utu$ to obtain
$d'=sutusutu=d$ with $F'=F$.
In either case $d'$ is distinguished of
value $4a$ in an equal-parameter $B_3$ subgroup
on $F'$. Hence $p'd'$ belongs to $D$ by P4 and
the equal-value property. Also $p'\in W^{F'}$,
since any nontrivial parabolic suffix of $p'$
would end with the only simple letter $t$ in $F'$
that is not a left descent of $d'$. Then $t d'=w_{F'}$
would be a factor of value $9a$. Thus $(p',d')$ has smaller cost, a
contradiction. This excludes all corrections and
proves P2 as before.

For zeros pass to the positive system of
Section~\ref{sub:zero}, taking factorizations through
the projected spherical subgroups as in
Corollary~\ref{cor:korderp2small}. A mixed $B_3$
gives $A_3$ if $b=0$ and three commuting generators
if $a=0$, by the matrix rule there. Thus each
$B_3,H_3$ still requiring attention is a $G$-translate
of an unchanged positive subgroup. Conjugate by
$G$ to use the original $F$. The signs in
Lemmas~\ref{lem:cornerHext} and~\ref{lem:cornerBext}
are then the same in the original representation, by
\cite[Lemma~3.5 and Theorem~3.6]{BonDyer}. Indeed an
external root of the positive system cannot be on the
original $F$, since its reflection would belong to $W_F$.
The latter lemma gives a suffix in the original
length. If $L(h)>0$ all its letters survive, so
it gives the same suffix in the positive system.
If $L(h)=0$, only $\widetilde C_3$ arises,
since in $\widetilde B_3$ the edge from $h$ to $u$ is odd.
Writing $p=p'sutush$ in the original group, the
$G$-component of $p'$ is $h$ because $p\in\widetilde W$.
Deleting the zero letters and conjugating the retained
letters as in Section~\ref{sub:zero} gives the reduced
suffix $h(sutus)h$ in the positive system. The first
three letters $utu$ of $d$ commute with $h$, so now
$pd$ has the earlier prefix $(p'h)(hdh)$ in this
system, with $hdh$ distinguished on $hFh$.
The prefix $p'h$ has positive-system length
$\widetilde\ell(p)-5$. The same longest-factor
argument makes it minimal on the right for $hFh$,
giving a pair of strictly smaller cost. Transfer back
by~\eqref{eq:zero}.
\end{proof}

\subsection{Maximal spherical subgroups of type \texorpdfstring{$D_4$}{D4}}
\label{sub:cornerDext}

\begin{lemma}\label{lem:cornerDext}
Let $F$ be a maximal spherical subset of type $D_4$,
with leaves $i,j,k$ and centre $b$. Suppose there
is no spherical subset of type $B_4$ or $H_4$.
Put $d=w_F i$ and $x=w_F i j$. Suppose $p\in W^F$
and a positive external root $\beta$ satisfies
\[
                p\beta<0,\qquad pd\beta>0,\qquad x\beta=\beta .
\]
Then some outside letter $h$ is joined only to $b$
in $F$, by exponent three. Put
$I=F\setminus\{j\}$ and $F'=I\cup\{h\}$.
The element $p$ has suffix $p_0=w_{F'}w_I$.
\end{lemma}

\begin{proof}
As $\ell(x)=10$, the cone inclusion of
Lemma~\ref{lem:cornerlonger} gives
$\|P_F\beta\|^2<2$. The fixed-space and sign
conditions give
\[
        P_F\beta=A\alpha_i-Z\alpha_j,\qquad Z>0,
\]
since $d\beta=j\beta$ and $p\alpha_j>0$.
For every outside letter $h$ we have
$M_h=\|P_F\alpha_h\|^2\ge1$ by maximality.
Set $c_l=|(\alpha_h,\alpha_l)|$ for $l\in F$.
By the inverse matrix in Lemma~\ref{lem:cornerlonger},
\[
 M_h=\sum_{l\ne b}c_l^2+
              \left(2c_b+\sum_{l\ne b}c_l\right)^2 .
\]
Under $M_h<2$, any attachment to $b$ must be a
single edge of exponent three. Otherwise at most two
leaves occur, with both exponents three if two occur.
For a lone leaf we have $M_h=2\cos^2(\pi/m)$,
so $4\le m<\infty$. Exponents four and five would
give a spherical $B_4$ or $H_4$ on $h$, the attached
leaf, the centre and another leaf. Thus $m\ge6$.
The same formula by polarization gives inner product
at least $1/2$ for any two of these projections. Hence
$\beta$ has only one outside coordinate as in
Lemma~\ref{lem:cornerexterior}. If $M_h>1$ that
coordinate is less than $\sqrt2$, since $M_h\ge3/2$.
Thus $\beta\in W_F\alpha_h$ by the same reflection
argument.

Use coordinates for the simple roots of $i,j,b,k$
in the order
\[
       (e_2+e_1)/\sqrt2,\quad(e_2-e_1)/\sqrt2,\quad
       (e_3-e_2)/\sqrt2,\quad(e_4-e_3)/\sqrt2 .
\]
The projected vector must be supported on the first
two coordinates. For two attached leaves the absolute
coordinates of $P_F\alpha_h$ are, up to permutation,
$(0,1,1,1)/\sqrt2$ or $(1,1,1,3)/(2\sqrt2)$.
For one attached leaf $i$ or $j$ all four coordinates
are nonzero. None works since $W_F$ acts by signed
permutations. For attachment to $k$ alone we have
$P_F\alpha_h=-\sqrt2\lambda e_4$ with
$\lambda=\cos(\pi/m)\ge\sqrt3/2$. Thus
$Z=\lambda$ and $A=\pm\lambda$.
For $A=\lambda$ the projection onto $i,b,k$ is
\[
          (3\lambda/2)\alpha_i+\lambda\alpha_b+
                                             (\lambda/2)\alpha_k
\]
of squared norm $3\lambda^2/2$. For $A=-\lambda$
the projection onto $b,k$ is
$2\lambda(2\alpha_b+\alpha_k)/3$ of squared norm
$4\lambda^2/3$. Both are in the positive cone with
norm at least one. Pairing the full projection with the
corresponding unit vector of $C$ contradicts
Lemma~\ref{lem:cornerprojection}.

This leaves the attachment at $b$ alone. Here
$-P_F\alpha_h=\alpha_i+\alpha_j+\alpha_k+2\alpha_b$
is the highest root of $F$. The positive radical
vector $\delta=\alpha_h-P_F\alpha_h$ gives the
projection of all roots on $F\cup\{h\}$ to roots
of $F$ as in Lemma~\ref{lem:cornerBext}. The only
possibility in the indicated fixed space with $Z>0$
is $-\alpha_j$. Thus $\beta=c\delta-\alpha_j$
with $c\ge1$. Since $p\delta$ is nonnegative,
$p$ inverts $\delta-\alpha_j$, the highest root
of $F'$. Every positive root of $F'$ outside $I$
has $h$-coordinate one and differs from that highest
root by subtraction of a nonnegative combination
on $I$. Hence $p$ inverts all these roots. They
are precisely the roots inverted by $w_{F'}w_I$,
so $p$ has the asserted suffix.
\end{proof}

\begin{theorem}\label{th:cornerlarger}
Suppose each maximal spherical subset is either a
product of factors of rank at most two and factors
of type $A_3,A_4$, or of type $B_3,H_3,D_4$.
At every nonnegative ordered weight satisfying
{\rm(T)} and $\ba=m_L$, all of {\rm(H1)--(H4)} hold.
\end{theorem}

\begin{proof}
Use the proof of Theorem~\ref{th:cornerallthree},
adding Proposition~\ref{prop:korderA} for the products.
The arguments for $B_3,H_3$ use only their maximality.
There is no spherical subset of type $B_4,H_4$ under
the present assumptions. On a $D_4$ apply
Lemma~\ref{lem:cornerHDshort} as before if the
spherical factor has length below nine.

If the minimum cost is at least $n+2$, the only new
possibility at a shortest corner index is a $D_4$
factor $k'$ of length nine with both distinguished
lengths eleven. Indeed the longest element is a singleton cell.
Otherwise both distinguished lengths are at most
eleven, whereas their sum must be at least
$2\ell(k')+4$.
Again both costs are $n+2$. In the trace calculation
use $d_L(k')$ as the selector on the right of
$t_{pk'}$. Since $k'\ne d_L(k')$ the trace still
vanishes, including when shortest indices of both
types occur in one row. Take $d=d_R(k')=w_F i$.
Its covers through a noncommuting letter have the
same value by the same simple arrows and can again
be removed. If $i$ is the centre this removes every
cover. Otherwise each remaining cover has the form
$x=w_F i j$ for distinct leaves $i,j$. A nonzero
correction therefore gives the three root signs and
equality of Lemma~\ref{lem:cornerDext}.

Write $p=p'\cdot p_0$ as in that lemma. The word
$d=i w_F$ has prefix $i w_I$ of length five, by
factoring $w_F$ with prefix $w_I$. Now
\[
          p_0(iw_I)=w_{F'}w_I i w_I=w_{F'}k,
\]
since the longest element on $I$ interchanges $i,k$
by conjugation. This prefix is distinguished of the
same value as $d$ by the diagram isomorphism sending
$i$ to $k$ and $j$ to $h$. As before $p'$ is minimal
on the right for $F'$ since a nontrivial suffix
would give the longest element of strictly larger
value. Hence we have a smaller cost. In the passage
to zero parameters every $D_4$ used here is unchanged
up to $G$-conjugacy, and $h$ is positive by its odd
edge to $b$. Thus the entire suffix survives in the
positive system.
\end{proof}

\begin{example}\label{ex:cornerstar}
Take three commuting leaves $i,j,k$, a centre $b$
with exponent three to each leaf, and one further
letter $h$ commuting with $b$ and having exponents
at least six to all three leaves. The maximal spherical subsets are $\{i,j,k,b\}$ and the pairs containing $h$ whose exponent is finite.
Here $\|P_F\alpha_h\|^2\ge3$ for $F=\{i,j,k,b\}$,
already using $1/2$ as a lower bound on the absolute
pairings with the leaves. The projection bound alone
therefore suffices in this example.
\end{example}

\subsection{A criterion independent of the spherical types}
\label{sub:cornerexteriorgeneral}

Here we give a condition on the edges leaving a
spherical subset. No restriction on its type or
rank is needed. For $h\notin F$ recall
$c_{hi}=\cos(\pi/m_{hi})$, with value one for an
infinite exponent. Consider the condition
\begin{equation}\label{eq:cornerexteriorgeneral}
       c_{hi}+c_{hj}\ge1
 \quad\text{for } h\notin F,\quad i,j\in F,\quad m_{ij}\ge3 .
\end{equation}
In particular this holds if each outside letter
fails to commute with every letter of $F$.

\begin{lemma}\label{lem:cornerantidominant}
Suppose $F$ is spherical and satisfies
\eqref{eq:cornerexteriorgeneral}. Let $\gamma$ be
a positive root outside $F$ such that
$(\gamma,\alpha_i)\le0$ for $i\in F$. For every
nonsimple positive root $\zeta$ on $F$ we have
\[
                         -(\gamma,\zeta)\ge1 .
\]
\end{lemma}

\begin{proof}
Write
\[
 \gamma=H+\sum_{i\in F} b_i\alpha_i,\qquad
 H=\sum_{h\notin F}a_h\alpha_h,\qquad
 A=\sum_{h\notin F}a_h,\qquad
 q_i=-(H,\alpha_i),\quad n_i=-(\gamma,\alpha_i).
\]
The numbers $q_i,n_i$ are nonnegative, and
\begin{equation}\label{eq:cornernormbudget}
         \sum_{i\in F} b_i(q_i+n_i)=(H,H)-1\le A^2-1.
\end{equation}
Each nonzero coordinate is at least one, as in
Lemma~\ref{lem:cornerprojection}. If $A<\sqrt2$,
then $H=A\alpha_h$ for one letter. Since
$A(\gamma,\alpha_h)\ge1$, reflection by $h$ gives
negative $h$-coordinate. Thus $\gamma=\alpha_h$,
and $n_i+n_j\ge1$ for every noncommuting pair
$i,j$ in $F$.

We prove the same pair inequality when $A\ge\sqrt2$.
Suppose to the contrary that $n_i+n_j<1$. Put
$J=\{i,j\}$, $\lambda=c_{ij}$ and let $G_J$ be
the simple Gram matrix on $J$. In column notation
\[
 G_J b_J=q_J-n_J+r,\qquad
            r_l=\sum_{k\in F\setminus J}c_{lk} b_k
                        \quad(l\in J).
\]
All entries of $G_J^{-1}$ are nonnegative.
Since $q_i+q_j\ge A$ by~\eqref{eq:cornerexteriorgeneral},
the contribution of $J$ in~\eqref{eq:cornernormbudget}
satisfies
\[
 \begin{aligned}
 b_J^{\mathsf T}(q_J+n_J)
 &= q_J^{\mathsf T}G_J^{-1}q_J
      -n_J^{\mathsf T}G_J^{-1}n_J
      +r^{\mathsf T}G_J^{-1}(q_J+n_J)\\
 &> \frac{A^2}{2(1-\lambda)}-\frac1{1-\lambda^2}.
 \end{aligned}
\]
For $m_{ij}\ge4$ the last quantity is at least
$A^2-1$, since $A^2\ge2$ and
$\lambda^2+\lambda-1>0$ for $\lambda\ge1/\sqrt2$.
This contradicts~\eqref{eq:cornernormbudget}.

For $m_{ij}=3$ the strict bound is $A^2-4/3$.
If $H$ had two nonzero coordinates then
$(H,H)\le A^2-2$, which is impossible. Write
$H=A\alpha_h$. If $h$ commutes with one letter
of $J$, its other exponent is infinite and
$q_J^{\mathsf T}G_J^{-1}q_J=4A^2/3$. If $h$
is joined to both and at least one exponent is
at least four, the same quadratic form is at
least $(1+\sqrt2/3)A^2$. Either bound gives
a contradiction. Thus $q_i=q_j=A/2$.
A further nonzero $b_k$ with $k$ joined to $h$
would contribute at least $A/2$ to the sum in
\eqref{eq:cornernormbudget}. A nonzero $b_k$ with
$k$ joined to $J$ would give
$r^{\mathsf T}G_J^{-1}q_J\ge A/2$.
Both exceed the available difference $1/3$.
By connectedness of the support of a root there
are no further letters.

The three letters $h,i,j$ now form an affine
$A_2$. Orthogonal projection onto $J$ sends
$\alpha_h$ to $-\alpha_i-\alpha_j$ and intertwines
the reflections with reflections in the projected
roots, since $\alpha_h+\alpha_i+\alpha_j$ is
radical. The only $A_2$ root pairing nonpositively
with $i,j$ is $-\alpha_i-\alpha_j$, so
$n_i+n_j=1$, a final contradiction.
Every nonsimple positive root has a noncommuting
pair in its support, and both coordinates are
at least one. The pair inequality proves the
assertion.
\end{proof}

\begin{lemma}\label{lem:cornersquarefree}
Let $F$ be as in Lemma~\ref{lem:cornerantidominant}.
If $p\in W^F$, $x\in W_F$, and $p x p^{-1}$ is
not length-additive, then $x$ is a product of
distinct simple generators.
\end{lemma}

\begin{proof}
There is a positive external root $\beta$ with
$p\beta<0$ and $p x\beta<0$. Take $\gamma$ in
$W_F\beta$ whose projection is in the closed
negative chamber, and write $\beta=g\gamma$,
$x\beta=g'\gamma$ with $g'=xg$. If a positive
root $\zeta$ on $F$ is inverted by $g$, then
\[
               -(\gamma,\zeta)=(\beta,-g\zeta)<1
\]
by Lemma~\ref{lem:cornerprojection}, since $-g\zeta$
is a positive unit root on $F$. By
Lemma~\ref{lem:cornerantidominant} every such
$\zeta$ is simple. The same holds for $g'$ using
$x\beta$.

An element inverting only simple roots is a product
of distinct commuting generators. Indeed the letters
in the suffix after the first commute by induction
on length. The first letter is distinct from the
others by reducedness, and the suffix sends its root
to a simple root only if it commutes with them all.
Thus $x=g'g^{-1}$ is a product of two such words.
Any common letters commute with both entire words
and cancel. The remaining letters are distinct.
\end{proof}

\begin{theorem}\label{th:cornerexteriorgeneral}
Suppose each maximal spherical $F$ satisfies
\eqref{eq:cornerexteriorgeneral}, or is a product
of factors of rank at most two and factors of type
$A_3,A_4$. At every nonnegative ordered weight
satisfying {\rm(T)} and $\ba=m_L$, all of
{\rm(H1)--(H4)} hold.
\end{theorem}

\begin{proof}
At a positive weight factor a shortest element
of a corner as $p\cdot k\cdot q$ through a maximal
spherical $F$, with $p,q^{-1}\in W^F$, preserving
the value as before. The second alternative is
covered by Corollary~\ref{cor:korderp2small} and
Proposition~\ref{prop:korderA}. In the first take
$J=\operatorname{supp}(k)$, so $p,q^{-1}$ are also
minimal for $J$. If $x\in W_J$ and $p x p^{-1}$
is not length-additive, Lemma~\ref{lem:cornersquarefree}
gives
\[
                   \ell(x)\le |J|\le\ell(k).
\]
Thus~\eqref{eq:cornerlonger} holds on $J$. Apply
Lemma~\ref{lem:cornershortest}, interchanging the
two ends if needed.

For zeros use Section~\ref{sub:zero} and the
projected spherical subgroups as in
Corollary~\ref{cor:korderp2small}. We verify the
conclusion of Lemma~\ref{lem:cornersquarefree} for
the positive system of an $F$ satisfying
\eqref{eq:cornerexteriorgeneral}. Conjugating by
$G$ removes the initial translate. Denote the
projected simple set by $\widetilde F$, take
$p\in\widetilde W^{\widetilde F}$ and
$x\in\widetilde W_{\widetilde F}$, and suppose
$p x p^{-1}$ is not length-additive in this system.
The two negative root signs in the preceding proof
hold in the original representation. Their root
$\beta$ is external to $F$ since all positive roots
on $F$ belonging to the positive system are on
$\widetilde F$.

Factor $p=p_0\cdot a$ in the original group with
$p_0\in W^F$ and $a\in W_F$. All letters of $a$
are zero letters, since otherwise $p$ would invert
a positive-system root on $F$. Hence $a$ normalizes
$\widetilde F$. The element $p_0$ inverts both
$a\beta$ and $(axa^{-1})a\beta$, so the preceding
lemma shows that $axa^{-1}$ is a product of distinct
letters on $F$. Its image in $G$ is trivial.
The subword of zero letters, being a product of
distinct letters, must therefore be empty. Conjugating
back gives $x$ as a product of distinct letters on
$\widetilde F$. This proves the required length bound
and hence the theorem by~\eqref{eq:zero}.
\end{proof}

\begin{example}\label{ex:cornerexteriorgeneral}
Let $F$ carry any finite Coxeter system, adjoin a
letter $h$, and prescribe arbitrary exponents
$m_{hi}\ge4$ for all $i\in F$. No spherical triple
contains $h$, by the triangle criterion, so the only
other maximal spherical subsets are of rank at most
two. The diagram hypothesis of the theorem therefore
holds with $F$ of type $B_4,H_4$ or of arbitrarily large
rank. Its application still requires {\rm(T)} and
$\ba=m_L$.
\end{example}

\subsection{Transfer using only finite parabolic projections}
\label{sub:korderftransfer}

\begin{theorem}\label{th:korderftransfer}
Let $Y\to X$ be a weak specialization with
\eqref{eq:height} and {\rm(T)} at both weights.
Suppose every word has a factor of the same
$Y$-value in a finite standard parabolic.
Then every two-sided $Y$-cell lies in a two-sided
$X$-cell. The projected basis and the integral transfer
of Section~\ref{sub:transferprior} hold for two-sided
cells. A left $Y$-cell satisfying~\eqref{eq:corneroptions}
lies in a left $X$-cell. If all the columns at $Y$
satisfy that test, containment and transfer hold on all
three sides. In particular this applies under P2 at $Y$.
In particular the leading ring at $X$ need not be
assumed right $s$-unital.
\end{theorem}
\begin{proof}
Compare \cite[Theorems~4.3 and~4.5]{SeriesIII} and
\cite[Theorems~3.3 and~3.8]{SeriesIV}. Here the two
equalities in~\eqref{eq:height} are hypotheses. They
hold, for instance, under {\rm(T)} for both orders
on the kernel as in Section~\ref{sub:prior}. Every
attaining factor at $Y$ still attains the value at
$X$ by the first equality. Hence we have
{\rm(H4)} and the equal-value property at both
weights by Theorem~\ref{th:korderfactor}. Use
$Q_e$, $\bar b_w$, $U_{\ge b}$ and $U_{>b}$ as
in Section~\ref{sub:transferprior}. Fix a left or a
two-sided $X$-cell $E$ of value $e$. We prove the
projection assertions without using the ambient
selector formula \cite[(3.1)]{SeriesIV}.

\smallskip
\noindent\emph{The finite parabolic projections.}
For a spherical $F$ take $p,q^{-1}\in W^F$.
On the integral coordinate lattice of the finite
$X$-section at $e$ consider the map
\[
 A^X_{p,q}(c_j)=[v^0](T_p c_j T_q)
                    \quad\text{into }Q_e .
\]
Applying~\eqref{eq:korderthrough0} to the inverse
indices and using $*$ gives
\begin{equation}\label{eq:korderleftoutput}
 A^X_{p,q}(c_j)
        =\Big(\sum_i f_i\widetilde t_{p i}\Big)
                           \widetilde t_{j q}
                    \qquad\text{in }J_X[e].
\end{equation}
Thus the map vanishes on this index if
$\ba_X(j q)>e$. Otherwise its image is supported
on the left $X$-cell of $j q$. Neither statement
requires length additivity of $p j q$.

Define $\pi_q$ on this finite lattice by the
diagonal $1_E(j q)$. This is a sum of finite
left $X$-cell projections. Indeed a finite
left equivalence lifts to a left equivalence
on multiplying by $q$ on the right. In the
left $\HH_F$-module filtered by the length of
the shortest left coset representative, the
section at $q$ has basis $C_j T_q$ given by the
images of $C_{j q}$. This follows from the
triangular bar construction, since all corrections
to $T_q$ in $\overline{T_q}$ use shorter cosets.
In particular higher values of $j q$ cause no
ambiguity. We have proved
\begin{equation}\label{eq:korderproject}
                   p_E A^X_{p,q}=A^X_{p,q}\pi_q .
\end{equation}

For a two-sided lower set $I$ at $Y$ put
$U(I)=\langle\bar b_w:w\in I,\ \ba_X(w)=e\rangle_\Z$
in $Q_e$. This lattice is spanned by
\begin{equation}\label{eq:korderraw}
 A^X_{p,q}(\bar b_k),\qquad
       k\in I\cap W_F,\quad \ba_X(k)=e ,
\end{equation}
using all spherical $F$. Here a finite $\bar b_k$
maps to the ambient one by parabolic restriction.
All the displayed vectors belong to $U(I)$,
because its scalar extension is the specialized
two-sided ideal on this primary section, with
constant basis. Conversely choose a length-additive
decomposition $w=p\cdot k\cdot q$ with $k$ a
factor attaining the $Y$-value and with the two
coset representatives minimal as in the proof
of Theorem~\ref{th:korderfactor}. The equal-value
comparison gives $k\in I$ if $w\in I$. The vector
in~\eqref{eq:korderraw} has top term at $w$ with
coefficient one and only shorter corrections by
triangularity. This proves the spanning assertion.

In the finite parabolic the integral hypothesis
holds on both zero sets by Section~\ref{sub:affinput}.
Each finite left projection preserves the lattice
for $I\cap W_F$ on its primary level, by the proof of
\cite[Theorem~3.3]{SeriesIV}. Indeed this intersection
is a two-sided lower set, since all finite parabolic
arrows are ambient arrows. Their sum $\pi_q$ therefore
preserves the lattice.
Thus~\eqref{eq:korderproject} proves
$p_E U(I)\subseteq U(I)$ integrally. Inversion
gives the same assertion for right cells.

\smallskip
\noindent\emph{Commutation on the finer level.}
Fix $b$ with $\psi b=e$ and identify the quotient
$U_{\ge b}/U_{>b}$ with the coordinate lattice of
$J_Y[b]$. The induced map $P_E$ of $p_E$ is
Bruhat triangular with diagonal $1_E$ as in
\cite[Lemma~4.1]{SeriesIII}. For each $F$ use the initial
tensor basis of Lemma~\ref{lem:doublefree} at
$Y$, with middle section $\mathcal Q_b(F)$.
Let $N$ send the column $(p,k,q)$ to the class of
\eqref{eq:korderraw} in this quotient.
Then
\begin{equation}\label{eq:kordern}
                     P_E N=N\delta ,
\end{equation}
where $\delta$ acts for fixed $p,q$ on the
middle factor by the operator induced by $\pi_q$
on the finite $Y$-level $b$ as in
\cite[Lemma~4.1]{SeriesIII}. Indeed
\eqref{eq:korderproject} passes to the quotient
since any discarded terms of higher $Y$-value
map into $U_{>b}$. The finite operator defining
$\delta$ commutes with \emph{every} finite left
coefficient operator at $Y$ by the proof of
\cite[Lemma~4.1]{SeriesIII}. In fact each summand
of $\pi_q$ is a right selector on the finite
$X$-level. On the finer quotient, expand its
multiplier in the specialized $Y$-basis and extract
the coefficient of degree $e$ after specialization.
This gives a sum of right coefficient operators at
$Y$, so finite {\rm(H4)} gives the asserted commutation.
The block of $\delta$ depends on $q$ and is independent of $p$.
No assertion of diagonality in the finite
$Y$-basis is needed.

Write $P_0,Q_0$ for the left and right bar
correction matrices of Lemma~\ref{lem:doublefree}
at $Y$, evaluated by taking degree zero after
specialization to $X$. This evaluation is
multiplicative on entries of nonpositive
$Y$-degree, since two nonpositive exponents can
have images summing to zero only if each image is zero.
The matrices still commute and are invertible
by triangularity. Let $\Phi$ be the constant
matrix of multiplication from the corrected
tensor basis at $Y$ to its ordinary level $b$.
Then
\begin{equation}\label{eq:korderphi}
                       \Phi=N P_0 Q_0 .
\end{equation}
In fact the multiplication matrix in the initial
basis has degree at most zero at $Y$ by
Lemma~\ref{lem:korderunit}. Its evaluation is
precisely $N$, since the quotient in the
$\bar b$-basis has the specialized $Y$-actions.
Apply the evaluation to the change to the
corrected basis, whose multiplication matrix
is constant.

By its block description $\delta$ commutes with
$P_0$. Equations~\eqref{eq:kordern}
and~\eqref{eq:korderphi} give
\[
                P_E\Phi=\Phi Q_0^{-1}\delta Q_0 .
\]
The operator on the right of $\Phi$ commutes
with every left coefficient operator at $Y$
in the corrected tensor basis. In fact that
left action fixes $q$ and has blocks in the
ring of finite left coefficient operators.
The operator $\delta$ commutes by its definition,
and $Q_0$ commutes by the commuting right
correction in Lemma~\ref{lem:doublefree}. The
maps $\Phi$ for all $F$ are jointly surjective
over $\Z$ and intertwine the coefficient
operators by Theorem~\ref{th:korderfactor}.
Thus $P_E$ commutes with all left coefficient
operators at $Y$ on the whole level. In
particular it commutes with its left leading
multiplications. For two-sided $E$ the same
proof by inversion gives right commutation.

Now apply \cite[Lemma~4.4(1)]{SeriesIII} in the
two-sided case and part (2) for an indicated
column. The diagonal $1_E$ is constant on the
relevant component. Taking $E$ to contain one
element of that component proves containment by
Theorem~\ref{th:korderfactor}. Under P2 at $Y$,
{\rm(T)} and {\rm(H4)} give {\rm(H3)} by
\cite[Corollary~4.10]{SeriesII}, so each $S_D$
is a singleton. Use inversion on the right.

For completeness, apply the last part of the proof
of \cite[Theorem~3.3]{SeriesIV} with the stability
just established. In the coordinate lattice $Q_e$
write $M[E]$ for the span of $E$. Then
\[
 p_E U(I)=U(I)\cap M[E]
       =\bigoplus_{w\in E\cap I}\Z\,p_E\bar b_w .
\]
Indeed every maximal Bruhat index of a nonzero
vector in the intersection belongs to $E\cap I$,
by unitriangularity. Subtract its coefficient times
$p_E\bar b_w$ and descend in the finite lower
intervals of the original support. On the quotient
for $I'\subseteq I$ from Section~\ref{sub:transferprior},
incomparability separates the two-sided summands.
Equal-value comparisons separate the one-sided
summands when these are used. By the containment
already proved, each summand on the chosen side
has its indices entirely in or entirely outside $E$.
On the inside summands $p_E$ is equivariant and
takes the specialized basis to the displayed basis
of the projected quotient. For two-sided $E$ the
primary level is the direct sum of its two-sided
sections with zero mixed products, so $p_E$ also
respects multiplication and $*$. The same projected
basis splits all inclusions over the coefficient
ring, which proves the assertion on base change.
\end{proof}

\subsection{A diagonal criterion for the finite factor formula}
\label{sub:gramtest}

We now use Xie's downward induction
\cite[\S\S3,9]{XieComplete}, replacing the all-pairs
estimate by a test on diagonal products. For the
passage from a spanning family of integral images
to a two-sided level ideal compare
\cite[round~11, \S\S7--8]{TangArchive}.
The spherical subsets may have any rank.
Take a positive integral weight, write $f=m_L$ as in
\eqref{eq:Gmax} and let $\Omega_N=\{x:f(x)=N\}$.
Each factor of an element of a standard parabolic lies in
that parabolic. By finite P12 we may compute the value of a
spherical factor on its support. Hence $f$ restricts to the
intrinsic factor maximum on every standard parabolic and
to the intrinsic $\ba$ on finite ones.

At an integer step $N\ge0$ suppose that
$\ba>N$ is exactly $f>N$,
that these values agree there, and that P1, P4 and P8
hold there. More explicitly, the set is lower for the
two-sided preorder, the values on it are monotone, the
trace bound holds and a leading coefficient at such an
output satisfies the cell conditions of {\rm(H2)}.
Write $Q_{\le N}$ for the quotient by this canonical
ideal and $\mathsf T_x$ for a standard image. Use the
surviving standard basis and the degrees recalled in
Section~\ref{sub:crit}. The test at this step is
\begin{equation}\label{eq:gramtest}
 f(x)<N\quad\Longrightarrow\quad
               \deg(\mathsf T_{x^{-1}}\mathsf T_x)<N .
\end{equation}

\begin{theorem}\label{th:gramtest}
Under the step hypotheses, \eqref{eq:gramtest} implies
$\{\ba=N\}=\Omega_N$ and the step hypotheses for $N-1$.
Thus if the test holds at every step, then $\ba=m_L$,
{\rm(T)} and P15 hold. Conversely these conclusions imply
the test at every step. In fact, $\ba=m_L$ alone implies
all these conclusions at a positive integral weight.
\end{theorem}

\begin{proof}
By \cite[Lemmas~3.4, 3.6--3.8]{XieComplete}, which
apply to an arbitrary Coxeter system under these step
hypotheses, the coefficient of degree $N$ in the quotient
product is the same in the surviving standard and canonical
bases. On the free lattice of surviving indices write this
product as $\circ$ and its basis as $t_x$. It is associative
by extraction of degree $2N$, with involution given by
inversion. With the basis orthonormal, cyclic symmetry
gives
\[
  \|t_x\circ t_y\|^2
     =\langle t_y,(t_{x^{-1}}\circ t_x)\circ t_y\rangle .
\]
Thus the diagonal test rules out a nonzero product with
either input of $f$-value below $N$. By cyclicity it also
rules out such an output. Every index of $\ba$-value $N$
occurs in the product, since discarded inputs cannot
contribute to surviving outputs. Thus its $f$-value
is $N$. Conversely an index of $f$-value $N$ has
$\ba\ge N$ by Theorem~\ref{th:finlower} and cannot
have $\ba>N$ by the step hypothesis. This proves the equality of
levels. The cell support of every leading coefficient
on this level follows from
\cite[Lemma~3.7(iii)--(iv)]{XieComplete}.

It remains to establish the ideal and trace conditions.
For a spherical $F$ use the finite section
$\mathcal Q_N(F)$ and the multiplication map
\[
 \HH_L\otimes_{\HH_F}\mathcal Q_N(F)
                \otimes_{\HH_F}\HH_L\longrightarrow Q_{\le N}.
\]
The map is defined because the higher middle values have
been discarded. For $k\in W_F$ of value $N$ and
$p,q^{-1}\in W^F$, the initial product $T_p C_k T_q$
has degree at most zero in the quotient. Its constant
coordinates are supported on $\Omega_N$. Both assertions
follow from Theorem~\ref{th:finlower}. Apply
Lemma~\ref{lem:doublefree}. Each corrected tensor has
bar-fixed image of degree at most zero in canonical
coordinates, so these coordinates are constant and equal
the constant coordinates of the initial product.

For $w\in\Omega_N$ take a reduced factorization
$w=p\cdot k\cdot q$ as above, absorbing the two parabolic
ends as in Theorem~\ref{th:finlower}. The constant vector
has coefficient one at $w$ and all other indices strictly
below $w$ in Bruhat order. Thus the images span exactly
the canonical span of $\Omega_N$ in the quotient.
This is a two-sided ideal, giving the required monotonicity.

For the trace take the corrected product in the full
algebra using the indicated canonical middle lifts.
Choose the column indexed by an attaining reduced
factorization of $w\in\Omega_N$ as above.
Every initial product in this sum satisfies
\[
        \tau(T_p C_k T_q)=\delta_{q,p^{-1}}\tau_F(C_k)
\]
Indeed $\tau(T_p T_j T_q)=\delta_{pj,q^{-1}}$
for $j\in W_F$, and the two shortest representatives
force $j=1$ whenever $pj=q^{-1}$. Thus the trace
of the sum has degree at most $-N$ by finite P1. At a
discarded output of value $M>N$ every initial product
has coefficient of degree at most $M-N$ by
Theorem~\ref{th:finlower}. The bound is strict for the
original column because $f(pk)=N$ and equality would
require a leading coefficient at $M$ with first input
$pk$, contrary to the higher cell conditions. In the
other terms the correction scalar makes it strict.
By P1 above $N$ the discarded terms contribute degrees
strictly below $-N$. Triangular induction on $w$ in
$\Omega_N$ now gives $\deg\tau(C_w)\le-N$.

The downward induction starts above a global bound
by \cite{CHbound} and Theorem~\ref{th:finlower}.
At its end \cite[Lemma~4.1]{SeriesII} gives {\rm(T)} and
Theorem~\ref{th:korderfactor} gives P15.

For the converse suppose simply that $\ba=m_L$.
Descend from above the maximum as before. The step
hypotheses give cyclicity at degree $N$ by
\cite[Lemma~3.7(ii)]{XieComplete}. An input $x$ with
$f(x)<N$ cannot occur in a nonzero degree-$N$ product,
since cycling it to the output would give a canonical
coefficient of degree $N$ at $x^{-1}$, whereas
$\ba(x^{-1})=f(x)<N$. Here we use the equality of the
two leading tables recalled above. This proves the test,
so the first implication carries the induction through.
\end{proof}

\subsection{Checking the upper bound on a dense set}\label{sub:gramdense}

\begin{corollary}\label{cor:korderm}
Assume that on a dense set of strictly positive
integral directions every canonical structure constant
at output $w$ has degree at most $m_L(w)$, for all $w$.
Then at every
ordered weight, including zero coordinates, each
word has a factor of the same value in a finite
standard parabolic. Property P15 holds at all
these weights, and A{\rm(a)} holds on all three
sides. In particular each two-sided cell meets
a finite standard parabolic. The number of
two-sided cells is at most
\[
                \left|\bigcup_{F\text{ spherical}}W_F\right|.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{th:finlower} gives equality on the dense set.
Thus P1 and P4 hold there by Theorem~\ref{th:gramtest}.
By \cite[Theorem~4.7]{SeriesII} we have {\rm(T)} and P12
at every ordered weight. First take an injective
positive weight. P4 gives $\ba_L\ge m_L$. A
strict inequality at a fixed word is witnessed
by one canonical structure constant exceeding
all the finitely many candidate values. The
constant and these values use only finitely
many sign tests, by the finite parabolic results
and triangularity. All strict signs at the
injective order hold on a nonempty open cone
by Lemma~\ref{lem:sign}, contradicting density.
For a general nonnegative weight take an injective
positive refinement. An attaining factor at the
refinement still has the same value as the word
by \cite[Theorem~4.5]{SeriesII}. Both orders on the
kernel satisfy {\rm(T)} by the preceding density
result. Use sign changes for the signed assertion.

Apply Theorem~\ref{th:korderfactor} on each level.
The number of possible levels is bounded by the
displayed cardinality, uniformly in the weight.
On each fixed zero set we now have P1, P4 and
{\rm(H4)} at every integral weight on that set.
Apply \cite[Theorem~5.1]{SeriesIII} on that domain.
Combining the finitely many arrangements, their
sign images and the coordinate hyperplanes proves
A(a) for all three partitions. As in the argument after
\cite[\S13.12(a)]{LusztigFirst}, every two-sided cell
contains an attaining finite factor, by P11 here.
The count follows because distinct cells are disjoint.
\end{proof}

\subsection{Cutting a square along a parabolic}\label{sub:gramcut}

The following test works also when the parabolic and
its proper subparabolics are infinite. We separate the
projection estimate, which uses only the minimality of
the outside representative, from the use of a shortest
failure of~\eqref{eq:gramtest}.

\begin{lemma}\label{lem:gramcut}
Use the step hypotheses above at
$N$. Choose a shortest $x$ with $f(x)<N$ and
$\deg(\mathsf T_{x^{-1}}\mathsf T_x)=N$.
Let $D\subseteq S$ be such that $W_D$ satisfies P4, P8 and
the finite factor formula. Write $x=U\cdot y$ for its
parabolic decomposition and suppose $\operatorname{supp} U=D$.
For some $w\in W_D$ of full support in $D$, the product
$y^{-1} w y$ is not length-additive. More precisely, if $h'$ is obtained from
$T_{U^{-1}}T_U$ by deleting its canonical terms of
intrinsic value greater than $N$, then $\deg h'<N$
and the standard terms of $h'$ of full support in $D$
alone contribute the entire degree-$N$ vector of
$\mathsf T_{x^{-1}}\mathsf T_x$ after multiplication
by $\mathsf T_{y^{-1}}$ and $\mathsf T_y$.
\end{lemma}

\begin{proof}
Write $g(h)=\mathsf T_{y^{-1}}h\mathsf T_y$ for $h\in\HH_D$,
taking the image in the quotient. For $K\subseteq D$ let
$\Pi_K$ be the standard coordinate projection onto $\HH_K$.
For $a=a_K\cdot a'$ and $b=b'\cdot b_K$ in $W_D$ with
$a_K,b_K\in W_K$ and $(a')^{-1},b'\in W^K$ we have
\[
             \Pi_K(T_a T_b)
               =\delta_{a',(b')^{-1}}T_{a_K}T_{b_K}.
\]
Indeed $\Pi_K$ is a parabolic bimodule map and the
coefficient at $T_k$ for $k\in W_K$ in $T_{a'}T_{b'}$
is $\tau(T_{a'} T_{b'k^{-1}})$, by minimality.
Consequently $\deg g(\Pi_K(T_a T_b))\le N$ as the
surviving product is
$\mathsf T_{y^{-1}a_K}\mathsf T_{b_K y}$.

For every $z\in W_D$ we claim
\begin{equation}\label{eq:gramcut}
              \deg g(\Pi_K C_z)\le N-\ba_D(z).
\end{equation}
Put $m=\ba_D(z)$ and take an attaining spherical factor
$z=p\cdot k\cdot q$ of value $m$ in $W_F$, with
$p,q^{-1}\in W^F$ by absorption. Use the finite ideal
unit $h_F$ of~\eqref{eq:fingramunit} of degree at most $-m$ for the values at
least $m$. In
\[
       T_p C_k T_q=(T_p C_k)(h_F T_q)
         =C_z+\sum_{u<z} A_u C_u
\]
the two factors in parentheses have standard degrees
at most $0,-m$, respectively. Thus the image under
$g\Pi_K$ has degree at most $N-m$ by the preceding
calculation, and $\deg A_u\le\ba_D(u)-m$ by
Theorem~\ref{th:finlower} applied inside $W_D$.
For $u<z$ the induction hypothesis bounds
$\deg g(\Pi_K C_u)$ by $N-\ba_D(u)$, so that
each subtracted term has degree at most $N-m$.
This proves \eqref{eq:gramcut} using no finiteness
condition on $W_K$ and no support hypothesis on $U$.

Set $h=T_{U^{-1}}T_U$. For $K\subsetneq D$ write
$U=V\cdot U_K$ with $V\in W^K$ and $U_K\in W_K$.
The projection formula gives
$\Pi_K h=T_{U_K^{-1}}T_{U_K}$, whence
$\deg g(\Pi_K h)<N$ since $U_Ky$ is a proper suffix
of $x$. Indeed full support gives $V\ne1$ and
$f(U_Ky)\le f(x)<N$, so minimality applies.
Delete from $h$ the canonical terms of
intrinsic value greater than $N$, obtaining $h'$.
The coefficient of $C_z$ in $h$ has degree at most
$\ba_D(z)$ and strictly less for $\ba_D(z)\ge N$,
by triangularity and P8 since $\ba_D(U)=f(U)<N$.
Thus $\deg h'<N$, and \eqref{eq:gramcut} shows that
the deletions do not change the coefficient of $v^N$
in any $g(\Pi_K h)$, including $K=D$.

Now
\[
          \sum_{K\subseteq D}(-1)^{|D|-|K|}\Pi_K h'
\]
is the part of $h'$ on standard indices of full support.
Its image under $g$ has degree $N$. If all the products
in the assertion were reduced, each standard index here
would have image of degree at most zero, contrary to
$\deg h'<N$.
\end{proof}

\subsection{An attaining factor in a parabolic prefix}
\label{sub:prefixkernel}

Use the step hypotheses of Theorem~\ref{th:gramtest}
at $N$. On the free integral lattice of surviving
indices write $\circ$ for the degree-$N$ product
of that proof, with the same orthonormal basis $t_z$
and involution $*$. Let $\mathscr B$ be the integral
span of all products, and let $\mathscr Z$ be the
two-sided annihilator for $\circ$. Cyclic symmetry gives
\begin{equation}\label{eq:prefixorth}
 \mathscr Z=\mathscr B^\perp
     =\{b:b^*\circ b=0\}.
\end{equation}
Indeed $\langle b\circ c,d\rangle
=\langle b,d\circ c^*\rangle$ gives the first equality
using also the analogous formula on the other side.
If $b^*\circ b=0$, then
$\|b\circ c\|^2=\langle c,(b^*\circ b)\circ c\rangle=0$
for every $c$. This puts $b$ in $\mathscr B^\perp$.

\begin{lemma}\label{lem:prefixorth}
Let $x$ be a shortest counterexample to~\eqref{eq:gramtest}.
For every $z$ shorter than $x$ we have
\[
 f(z)<N\ \Longrightarrow\ t_z\in\mathscr Z,
 \qquad
 f(z)=N\ \Longrightarrow\ t_z\in\mathscr B.
\]
\end{lemma}
\begin{proof}
The first assertion follows from minimality
and~\eqref{eq:prefixorth}. For the second take a
factorization $z=p\cdot k\cdot q$ attaining $N$
in a spherical $F$, with $p,q^{-1}\in W^F$.
In the quotient the constant vector of $T_p C_k T_q$
belongs to $\mathscr B$. Indeed~\eqref{eq:finestimate}
expresses this product as a sum of products of
degrees at most $0$ and $-N$ before multiplication.
After scaling the second factor by $v^N$, extraction
of the constant term thus uses only $\circ$ on
the two constant vectors. These vectors are integral.
For the scaled unit this follows from the residues
computed in Theorem~\ref{th:finlower}. The resulting vector is
$t_z$ plus terms at strictly shorter surviving indices
by triangularity. The terms at $f<N$ vanish by the
first assertion and orthogonality, and those at $f=N$
belong to $\mathscr B$ by induction on length.
\end{proof}

\begin{theorem}\label{th:prefixkernel}
Let $x$ be as in Lemma~\ref{lem:prefixorth}.
For a standard parabolic $W_D$ satisfying
{\rm(T)} and the finite factor formula, take the
parabolic factorization $x=U\cdot y$, $U\in W_D$
and $y$ shortest in $W_D y$. Suppose
\[
    U=p\cdot k\cdot q,\qquad
    k\in W_F,\quad F\subseteq D\text{ spherical},
    \quad p,q^{-1}\in W_D\cap W^F,\quad
    \ba_F(k)=\ba_D(U).
\]
Then $p=1$. Moreover, if $W_D$ has {\rm(H1)--(H4)},
every proper suffix of $U$ has strictly smaller
value than $U$.
\end{theorem}
\begin{proof}
Denote the basis in the intrinsic leading ring $J_D$
by $b_u$. Define the integral map $\Phi$ by
$\Phi(b_u)=t_{uy}$ if $f(uy)\le N$ and $0$ otherwise.
This is precisely the constant vector of
$\mathsf T_{uy}$, since a discarded standard index
has only strictly negative coordinates in the quotient.
With $g(h)=\mathsf T_{y^{-1}}h\mathsf T_y$ we have
\begin{equation}\label{eq:prefixkernel}
 \Phi(b_u)^*\circ\Phi(b_z)
   =[v^N]g(T_{u^{-1}}T_z)
   =\lambda(b_u^* b_z),\qquad
 \lambda(b_l)=[v^{N-\ba_D(l)}]g(C_l).
\end{equation}
The first identity uses parabolic minimality. For
the second one may replace the two standard inputs
by canonical ones, since on every pair of standard
inputs the degree after $g$ is at most $N$.
By~\eqref{eq:gramcut} with $K=D$, the term at a
canonical output $l$ can contribute only through
its intrinsic leading coefficient. These coefficients
are the product in $J_D$ by the equal-value property
of the intrinsic leading table. Here the proof
of~\eqref{eq:gramcut} requires no support condition on $U$.

The left kernel of the vector-valued form
$(b,c)\mapsto\lambda(b^*c)$ is a left ideal by
associativity, since
$\lambda((ab)^*c)=\lambda(b^*(a^*c))$.
By~\eqref{eq:prefixorth}
and~\eqref{eq:prefixkernel} it is exactly
$\Phi^{-1}(\mathscr Z)$, as is seen by testing $c=b$
for one inclusion. If $p\ne1$, then $k q y$
is a proper suffix of $x$ and has $f$-value
less than $N$. Hence $b_{kq}$ is in this kernel.

Put $e=\ba_D(U)$. The product $T_p C_k T_q$ in
the intrinsic section at $e$ has constant vector
\[
      b_U+\sum_{\ell(u)<\ell(U)}m_u b_u
        =\Big(\sum_j f_j\widetilde b_{p j}\Big)b_{kq},
\]
where $f_j$ are the finite leading unit coordinates
and $\widetilde b$ means zero off level $e$.
This is the inverse form of~\eqref{eq:korderthrough0}
and triangularity, since $\ba_D(kq)=e$.
Thus this vector belongs to the left kernel.
Its image belongs to $\mathscr Z$ and is $t_x$
plus terms at strictly shorter surviving indices.
By Lemma~\ref{lem:prefixorth} and orthogonality,
all coefficients at shorter indices of $f$-value
$N$ vanish. Every other shorter term is already
in $\mathscr Z$. Consequently $t_x\in\mathscr Z$,
contrary to the choice of $x$.

More generally this argument shows that the left kernel
contains no vector of the form $b_U$ plus shorter terms.
Assume now {\rm(H1)--(H4)} on $W_D$. On the intrinsic
level $e$ every left coefficient operator $A$ of the
Hecke algebra preserves the kernel. In fact for each
vector $b$ on this level there is a finite sum $a$
of signed row selectors with $a b=b$, by {\rm(H3)}.
By {\rm(H4)} the operator $A$ commutes with right
leading multiplication, so
\[
                        A(b)=A(a)b .
\]
This is in the left kernel whenever $b$ is.

If a proper suffix has the value $e$, so does $sU$
for some left descent $s$ of $U$, by P4. As before,
$b_{sU}$ belongs to the kernel. Take the constant
coefficient operator of left multiplication by $C_s$
in this section. The simple multiplication rule takes
$b_{sU}$ to $b_U$ plus terms of strictly smaller length,
contradicting the preceding paragraph.
\end{proof}

\subsection{A parabolic reduction for P2}\label{sub:strip}

Assume a positive integral weight and $\ba=f=m_L$.
By Theorem~\ref{th:gramtest} we have {\rm(T)} and P15.
These hypotheses also hold on every standard parabolic.
Indeed, for $z\in W_D$, Theorem~\ref{th:finlower} in
$W_D$ and the unchanged parabolic products give
$f(z)\le\ba_D(z)\le\ba(z)=f(z)$. Now apply
Theorem~\ref{th:gramtest} inside $W_D$. At a fixed positive value $e$
write $P(z)=t_z^*t_z$ if $\ba(z)=e$ and $P(z)=0$
if $\ba(z)<e$. Write $U_K$ for the maximal right parabolic
factor of $U$ on $K$.

\begin{lemma}\leavevmode\label{lem:strip}
Let $A,B,I\subseteq S$ with $A$ nonempty, $A\cap I=\varnothing$
and $B\subseteq I$. Suppose that every $i\in I\setminus B$
fails to commute with at least one letter in $A$.
Let $U\in W_{A\cup B}$ and $y\in W_I$ with $y$ shortest
in $W_B y$. If $\ba(U)<e$ and $\ba(Uy)\le e$, then
\begin{equation}\label{eq:strip}
  \sum_{A'\subseteq A}(-1)^{|A|-|A'|}
                  P(U_{A'\cup B} y)=0 .
\end{equation}
\end{lemma}
\begin{proof}
Put $M=A\cup B$. We first show that $y^{-1} w y$
is length-additive for every $w\in W_M$ whose support
contains $A$. Write $w=u\cdot\delta\cdot v$ in the
double coset rule on $I$, with $u,v\in W_I$ and $v$
shortest on the left for $R=I\cap\delta^{-1}I\delta$.
By support in this reduced factorization,
$u,v\in W_{I\cap M}=W_B$ and
$\operatorname{supp}(\delta)$ contains $A$.
In fact $R\subseteq B$. Otherwise
take $i\in R\setminus B$. In the reduced equality
$\delta i=i'\delta$ we must have $i'=i$ by support.
This forces every letter in $\delta$ to commute with $i$.
Indeed in passing by braid moves from $i\delta$ to
$\delta i$ the unique $i$ can only commute past other
letters. The letters to its left always commute with it,
so a longer braid involving it cannot be the first
such move. This contradicts the hypothesis on $A$.
Consequently $vy$ is still shortest on the left for
$R$, since for $r\in R$ one has
$\ell(rvy)=\ell(rv)+\ell(y)>\ell(vy)$.
Both $y^{-1}u$ and $vy$ are reduced as written. The double
coset rule proves the claim.

Now $y$ is shortest on the left for $M$. Apply the calculation
of Lemma~\ref{lem:gramcut} with $N=e$, $D=M$ and
$h=T_{U^{-1}}T_U$. For $K\subseteq M$ we have
\[
 [v^e]\,g(\Pi_K h)=P(U_K y),\qquad
           g(h')=\mathsf T_{y^{-1}} h'\mathsf T_y .
\]
Indeed all the $U_K y$ are suffixes of $Uy$. The proof
of~\eqref{eq:gramcut} uses only parabolic minimality of $y$
and the degree bounds. As $\ba(U)<e$, deleting the
canonical terms of $h$ of value above $e$ leaves the
displayed coefficients unchanged and gives degree
strictly below $e$. Take the alternating sum over $K=A'\cup B$.
Only standard indices with support containing $A$ remain.
By the first part each passes through $g$ with degree
at most zero, proving~\eqref{eq:strip}.
\end{proof}

\begin{corollary}\label{cor:strip}
Suppose P2 holds on all proper standard parabolics.
If a row $D$ of value $e$ fails P2, it is disjoint from
every proper standard parabolic. Among all expressions
\[
                 p\cdot d\in D,\qquad p\in W^I,
   \qquad d\text{ distinguished of value }e\text{ in }W_I,
                \quad I\subsetneq S ,
\]
take one minimizing $\ell(p)$. There is a unique last
letter $t$ of $p$, and
\[
 I=S\setminus\{t\}=\operatorname{supp}(d),\qquad
       \{s\in I:m_{st}\ne2\}\subseteq\operatorname{supp}(p).
\]
In particular $\ell(p)$ is at least one plus the number
of neighbours of $t$.
\end{corollary}
\begin{proof}
If $D$ meets a proper parabolic, it contains an intrinsic
distinguished element $d$ there. The signed idempotent
$n_dt_d$ remains an idempotent in the ambient leading ring
and has norm one. The integral projection argument in the proof
of Theorem~\ref{th:korderp2} gives the selector on $D$.
In general, the same argument applies as soon as $D$
contains $u$ with $P(u)=n_dt_d$, since then $t_u t_u^*$
is an integral idempotent of norm one.

We can assume $W$ infinite, since P2 holds in finite type.
A pair exists by taking an attaining spherical factor,
absorbing parabolic ends and lifting the intrinsic right
cell as in Theorem~\ref{th:korderp2}. This lifting works for
any standard parabolic by the same coset filtration.
If $p$ ends in $t$, then $td$ has value $e$. Were
$\{t\}\cup\operatorname{supp}(d)$ proper, absorbing the
right end of $pt$ into that parabolic and lifting its
intrinsic row would give a shorter pair. Thus
$I=\operatorname{supp}(d)=S\setminus\{t\}$, and $p$
has no other last letter.

Put
\[
 B=(I\cap\operatorname{supp}(p))\cup\{i\in I:m_{it}=2\}.
\]
If $B\ne I$, write $d=j\cdot y$ with $j\in W_B$ and $y$
shortest in $W_B y$. Then $\ba(pj)<e$, since otherwise
the prefix $pj$ belongs to $D$ and lies in the proper
parabolic on $B\cup\{t\}$. Apply Lemma~\ref{lem:strip}
to $A=\{t\}$ and $U=pj$. Since $U_B=j$, it gives
$P(pd)=P(d)=n_dt_d$, a contradiction.
\end{proof}

\section{Reduction to the 2-spherical parabolics}\label{sec:visual}

Suppose $m_{st}=\infty$. Every braid relation lies
in $S\setminus\{s\}$ or in $S\setminus\{t\}$.
For positive integral weights Tang proved that the
global degree bound in the standard basis is the
maximum of the two bounds on these factors, for
arbitrary intersection
\cite[round~4, statement and \S7(1)]{TangArchive}.
For an amalgam of two finite standard parabolics,
Tang also obtained P1--P15 at positive ordered weights
under the finite P-properties, balanced leading data
and a splitting hypothesis
\cite[round~5, ordered weights, \S\S0,9]{TangArchive}.
We show that the values and one-sided cells also
admit a reduction to these two sets. What has to
be controlled in the Hecke algebra is the contribution
from their intersection when two consecutive factors
are multiplied. Neither the size of the intersection
nor the relative size of the weights is restricted.
The free-product case appears in
\cite[round~16, free product closure, \S\S1,7,9--12]{TangArchive}.
In particular, (7.1) and \S10 there determine the left
cell from the last syllable attaining the maximum.
Inversion gives the first attaining syllable for right cells.
For positive integral weights, the finite-overlap note
\cite[round~17, opening and \S\S7,10]{TangArchive}
proves closure when $W_I$ is finite and also when
both factors have finite distinguished sets. The
second case uses the completion argument in the
infinite-overlap note of the same round, \S\S9--14.
Below we compare canonical coordinates directly at
each level, including when all three groups and both
sets of distinguished elements are infinite.

\subsection{Values and one-sided cells}\label{sub:vdata}

Use~\eqref{eq:visual} and the factorizations
\eqref{eq:vnormal}--\eqref{eq:vblock}. Write $\ba_D$
for the value in $W_D$ at the induced weight, and
$[k]_{R,D}$ for a right cell there. At the beginning
of the list include
\[
              D_0=I,\qquad p_0=1,\qquad k_0=\pi_I(w),
                   \qquad w=k_0\cdot q_0.
\]
Put
\begin{equation}\label{eq:vheight}
              f(w)=\max_{0\le i\le m}\ba_{D_i}(k_i).
\end{equation}
At the \emph{first} index attaining this value record
\begin{equation}\label{eq:vrow}
              \big(p_i,D_i,[k_i]_{R,D_i}\big).
\end{equation}
Thus $I$ takes precedence in a tie at the beginning.
For left cells apply the same prescription to $w^{-1}$,
including the corresponding $I$-term at the other end.

\begin{theorem}[Visual amalgamation]\label{th:visual}
At a nonnegative integral weight in~\eqref{eq:visual}
suppose {\rm(H1)--(H4)} hold for $W_A$ and $W_B$.
Then they hold for $W$ and
\[
                        \ba(w)=f(w).
\]
Two elements are in the same right cell exactly when
\eqref{eq:vrow} agrees. For data $(p,D,R)$ the
distinguished element and sign are $p d p^{-1}$ and
$n_d$, where $d$ is distinguished in $R$. The inverse
rule gives the left partition, and the join gives the
two-sided partition. In particular P1--P15 pass to the
amalgam at positive integral weights.

At a nonnegative ordered weight the same conclusions
about values, cells and distinguished elements hold
under the following finite realization hypothesis.
For every finite list of elements of the ambient
lattice $\Lambda$ there exists a single nonnegative
integral weight realizing their signs and satisfying
{\rm(H1)--(H4)} in both factors at its restrictions.
\end{theorem}

\begin{example}\label{ex:vA}
Let $m_{sr}=3$, $m_{rt}=4$, $m_{st}=\infty$, with
all weights one. Take $A=\{s,r\}$, $B=\{r,t\}$.
For $w=srts$ the normal form has representatives
$s,rt,s$ and $c=1$. The three entries in
\eqref{eq:vblock} are $sr,rt,s$. Each has value
one. The first data have $p=1$, $D=A$, $k=sr$,
giving distinguished element $s$. For $rsrts$
the representatives are $rs,rt,s$. Now $k_1=rsr$
has value three although $rs$ has value one.
The $r$ at the common boundary is used in both
$k_1$ and $k_2$. For the word $rst$ the first
attainment is at $k_0=r$.
\end{example}

We first collect two parabolic facts. Properties
{\rm(H1)--(H4)} pass to standard parabolics by
\cite[Proposition~3.4]{SeriesII}. Apply this inside
the two factors. In particular their values on $W_I$
agree with the intrinsic one.
Consequently $f$ agrees with $\ba_D$ in each factor.
For $m>0$ the initial $I$-term is bounded by the
first block value, since $\pi_I(w)=\pi_I(k_1)$.
This observation at both ends gives $f(w)=f(w^{-1})$.

Also, for $u\in W^D$, the map $h\mapsto u h$ on
$W_D$ preserves right comparisons. For positive weights on
$D$ this is \cite[Proposition~9.11(b)]{LusztigBook}.
See also \cite[Lemma~4.3]{GeckRelative}. To include
zeros, in the basis
$T_x C_h$, $x\in W^D$, the right parabolic action
is block diagonal. The change to $C_{xh}$ is triangular
in representative length with identity diagonal, by
the argument of~\eqref{eq:induce}. Thus the same
blocks still occur on the diagonal. Recall also that
$\pi_D$ preserves right comparisons in the opposite
direction, from the ambient system to $W_D$.

\begin{lemma}\label{lem:vtransport}
For $D\in\{I,A,B\}$, $p\in W^D$ and $h\in W_D$,
$f(p h)$ is constant as $h$ varies in its right
$W_D$-cell. For $D\in\{A,B\}$ one has
\begin{equation}\label{eq:vrec}
          f(p h)=\max\{\ba_D(h),f(p\pi_I(h))\}.
\end{equation}
For $h\notin W_I$ the second term is the maximum of
all entries strictly before the block $h$ in $p h q$
whenever $q^{-1}\in W^D$.
\end{lemma}
\begin{proof}
If $h\notin W_I$, the block is~\eqref{eq:vblock}.
The preceding block uses just $\pi_I(h q)=\pi_I(h)$
from this suffix. Repeating this computation shows
that the entire earlier list is the one in $p\pi_I(h)$.
For $h\in W_I$, $f(p h)\ge\ba_I(h)$. Indeed if
$p\ne1$, the last block ends in $h$ with lengths
adding, and if $p=1$ there is equality. This proves
\eqref{eq:vrec}.

Prove constancy first for $D=I$ by induction on the
number of syllables in $p$. For $p\ne1$ write
$p=p' x$ with $x$ the last representative, in
$W_E\cap W^I$ for $E=A$ or $B$. Then $p'\in W^E$.
Right equivalent $h,h'$ in $W_I$ give right equivalent
$x h,x h'$ in $W_E$. Their $I$-prefixes are right
equivalent in $W_I$. Apply~\eqref{eq:vrec} in $E$
and induction at $p'$. This proves the $I$ case.
For general $D$ apply~\eqref{eq:vrec} once more with
the prefix projection. In particular, when the first
attainment is at a block $h\in W_D\setminus W_I$,
its whole right cell in $W_D$ avoids $W_I$, since
$f(p\pi_I(h))<\ba_D(h)$ throughout that cell.
\end{proof}
For example, let $m_{st}=\infty$, $L(s)=2$ and $L(t)=3$.
With trivial intersection the three syllables of $sts$
have values $2,3,2$. The first attainment has $p=s$,
$D=\{t\}$ and $d=t$, so Theorem~\ref{th:visual}
gives $\ba(sts)=3$ and distinguished element $sts$.
If $L(s)=0$ with $L(t)=3$, the same data still apply.
When both weights vanish the initial intersection
takes precedence, giving one right cell with
distinguished element $1$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.9cm,y=.73cm]
\node (a) at (0,0) {$W_A$};\node (i) at (1,-1) {$W_{A\cap B}$};\node (b) at (2,0) {$W_B$};
\node (w) at (1,1) {$W$};\draw[->] (i)--(a);\draw[->](i)--(b);\draw[->](a)--(w);\draw[->](b)--(w);
\end{tikzpicture}
\caption{Parabolic inclusions at a missing finite exponent. The common parabolic need not be finite.}
\end{figure}

\subsection{Projection between two parabolics}\label{sub:hcompress}

Write $E_B$ for standard projection onto $\HH_B$,
keeping exactly the $T$-coordinates indexed by $W_B$.
An element has the same degree in standard and
canonical coordinates, and at its highest degree
the two coefficient vectors agree. This follows
from strict negativity in the triangular changes.
For projection to a finite parabolic in standard
coordinates see \cite[Lemma~6.2 and Proposition~6.3]{TangSharp}.
We need bounds in canonical coordinates, including the
equality cases, for arbitrary standard parabolics when the product
on each side of a projection is taken at a different
level.

\begin{lemma}\label{lem:hcompare}
Let $W_R\subseteq W_B$ be standard parabolics and
assume {\rm(H1)--(H4)} in $W_B$ at a nonnegative
integral weight. For $k\in W_B$ and $l\in W_R$
put $\alpha=\ba_B(k)$ and $\mu=\ba_R(l)$.
Then
\begin{equation}\label{eq:hrestrict}
            \deg[C_l] E_R(C_k)\le\mu-\alpha .
\end{equation}
Equality implies
\[
         l\sim_R^{W_R}\pi_R(k),\qquad
         l^{-1}\sim_R^{W_R}\pi_R(k^{-1}).
\]
Conversely for $u,v^{-1}\in W_B\cap W^R$ and
$z\in W_B$ of value $\beta$,
\begin{equation}\label{eq:hlift}
             \deg[C_z] T_u C_l T_v\le\beta-\mu.
\end{equation}
Equality requires $z\sim_R^{W_B}u l$ and
$z\sim_L^{W_B} l v$. Superscripts here specify the
group in which a cell is taken.
\end{lemma}
\begin{proof}
Take $d$ distinguished in the right cell of $k$
in $W_B$. By the leading selector in {\rm(H3)},
\begin{equation}\label{eq:hdefect}
 C_k=v^{-\alpha} n_d C_d C_k+\sum_j c_j C_j,
           \qquad \deg c_j<\ba_B(j)-\alpha.
\end{equation}
For an output of another value this strict bound
uses {\rm(H2)}. The coefficients of $C_l$ in
$E_R(C_d C_k)$ have degree at most $\mu$. In fact
write
\[
   C_d=\sum_x T_x A_x,\qquad C_k=\sum_x T_x B_x
     \qquad (x\in W_B\cap W^R,\ A_x,B_x\in\HH_R).
\]
Then $E_R(C_d C_k)=\sum_x A_x^*B_x$, since
$d=d^{-1}$ and
$E_R(T_{x^{-1}}T_y)=\delta_{xy}T_1$ by the standard
trace. The two coefficient lists have degrees at
most zero. At degree $\mu$ we can use only the
two leading terms. Hence equality requires
\[
      d=x h',\quad k=x h,\qquad
       \gamma^{W_R}_{(h')^{-1},h,l^{-1}}\ne0 .
\]
Here and below $\gamma^{W_R}$ is computed in $W_R$.

Fix $l$. If~\eqref{eq:hrestrict} fails, take $k$
maximizing the excess of the left side over the
right side. This is possible since
$\deg E_R(C_k)\le0$ and the values $\ba_B(k)$ are
bounded integers by Section~\ref{sub:properties},
including at zero coordinates. Every summand of the defect
in~\eqref{eq:hdefect} has strictly smaller excess
after projection. Explicitly, if the positive maximum
is $M$, then
\[
 \deg\big(c_j[C_l]E_R(C_j)\big)
 <\ba_B(j)-\alpha+\mu-\ba_B(j)+M
 =\mu-\alpha+M .
\]
The first term has degree at most $\mu-\alpha$.
This contradiction proves the bound. At equality the same
calculation leaves only the first term. Therefore
$l\sim_R^{W_R}(h')^{-1}=\pi_R(d)\sim_R^{W_R}\pi_R(k)$.
Apply inversion as well.

For~\eqref{eq:hlift} fix $u,v,z$ and maximize the
excess over $l$. Again there is an upper bound,
since all three factors have degree at most zero
and the two product degrees are bounded by the
standard bound in $W_B$. Use~\eqref{eq:hdefect} in
$W_R$ for $l$ with its right cell distinguished
element $e$. The product
$(T_u C_e)(C_l T_v)$ has $C_z$-coefficient of
degree at most $\beta$, since the two factors are
standard at degree zero with indices $u e,l v$.
This proves the estimate as before. Equality
requires $\gamma^{W_B}_{u e,l v,z^{-1}}\ne0$.
Thus $z\sim_R^{W_B}u e\sim_R^{W_B}u l$ by the
parabolic comparison above, and $z\sim_L^{W_B}l v$.
\end{proof}

\subsection{Products through the common parabolic}\label{sub:vthrough}

At the integral weight of Theorem~\ref{th:visual},
$f$ takes only finitely many values by the bounds in
the two factors. Work downwards through these values.
For a given $N$ suppose the canonical span at $f>N$
is a two-sided ideal, as is automatic at the highest
value. Denote the quotient by $\mathcal Q_N$. Use
the same symbols for images, and take the degree
of a vector in the surviving canonical basis.
The surviving standard vectors also form a basis
with the same degree and highest coefficient vector.
Indeed the changes are triangular, with strictly
negative corrections. A removed standard vector
has strictly negative degree in the quotient. Both
the bar and the involution $*$ descend.

For $D\in\{I,A,B\}$ and $p,q^{-1}\in W^D$ put
\[
        S_D(p,h,q)=T_p C_h T_q,\qquad
                 h\in W_D,\qquad \alpha=\ba_D(h).
\]
The case $h\in W_I$ is allowed even when $D\ne I$.
The following estimate distinguishes factors of
$C_h$ supported on the intersection from all its
other terms.

\begin{lemma}\label{lem:vthrough}
In $\mathcal Q_N$ the product $S_D(p,h,q)$ is
zero for $\alpha>N$. Otherwise
\begin{equation}\label{eq:vsandwich}
              \deg S_D(p,h,q)\le N-\alpha .
\end{equation}
The inequality is strict if $f(p h)<N$ or
$f(h q)<N$. If $\alpha=N$ and $(p,D,[h]_{R,D})$
is the first datum, in the sense that
\[
  (D=I,\ p=1)\qquad\text{or}\qquad
  (D\ne I,\ h\notin W_I,\ f(p\pi_I(h))<N),
\]
the degree-zero vector is $C_{p h q}$ when $f(p h q)=N$,
and zero otherwise.
\end{lemma}
\begin{proof}
For $\alpha>N$ use the ideal property at the index
$h$. For the other assertions induct on the total
number of syllables of $p,q$ in~\eqref{eq:vnormal}.
Prove the assertion for $I$ first at each count.

For $D=I$ all products $p u q$, $u\in W_I$, add
lengths if one side is empty, or the last syllable
of $p$ and the first of $q$ are on different sides.
Indeed $p,q^{-1}$ are shortest for $I$ and the two
forms cannot combine at their junction. The degree
is then at most zero, with only $T_{p h q}$ possible
at degree zero. Both $f(p h)$ and $f(h q)$ are at
least $\alpha$ by the last block and its inverse,
so this proves the assertions in these cases.

Otherwise the facing syllables are on the same
side $E\in\{A,B\}$. Write
\[
       p=p' x,\quad q=y q',\qquad
       x,y^{-1}\in (W_E\cap W^I)\setminus\{1\},
       \qquad p',(q')^{-1}\in W^E .
\]
Using~\eqref{eq:hlift} in $W_E$ gives
\begin{equation}\label{eq:vlift}
 S_I(p,h,q)=\sum_{u\in W_E} b_u S_E(p',u,q'),
 \qquad \deg b_u\le\ba_E(u)-\alpha .
\end{equation}
The two removed syllables lower the induction
parameter. By induction each surviving summand
has degree at most
$(\ba_E(u)-\alpha)+(N-\ba_E(u))=N-\alpha$. Equality requires $u\sim_R^{W_E}x h$
and $u\sim_L^{W_E}h y$. By Lemma~\ref{lem:vtransport}
we have $f(p'u)=f(p h)$ and $f(u q')=f(h q)$ in this
case. Thus either strict input inequality excludes
equality by induction. This proves the $I$ case.

Now take $D\ne I$. For $h\in W_I$ the $I$ case
applies directly. For $h\notin W_I$ split the middle
as $C_h-E_I(C_h)$ and $E_I(C_h)$. All the standard
products in the first part add lengths by
\eqref{eq:vblock}. Their degree is at most zero,
and the only possible term of degree zero is
$T_{p h q}$. Also $f(p h),f(h q)\ge\alpha$.
For the projected part use~\eqref{eq:hrestrict} to get
\begin{equation}\label{eq:vproj}
       T_p E_I(C_h)T_q=\sum_{l\in W_I}c_l S_I(p,l,q),
               \qquad \deg c_l\le\ba_I(l)-\alpha .
\end{equation}
The $I$ case at the same count gives the bound.
For equality, $l\sim_R^{W_I}\pi_I(h)$, so
\[
          f(p l)=f(p\pi_I(h))\le f(p h).
\]
The inverse argument gives the corresponding right
inequality. Either strict input condition therefore
rules out equality. In fact the projected part has
strict bound as soon as $f(p\pi_I(h))<N$. In this
case at $\alpha=N$ only the additive term can
contribute at degree zero. Its index has $f\ge N$
by~\eqref{eq:vblock}, proving the last assertion.
\end{proof}

\begin{lemma}\label{lem:vproduct}
In $\mathcal Q_N$ any product $T_x T_y$ has degree at
most $N$. Equality requires $f(x),f(y)\ge N$. For a
product $C_x C_y$ equality requires $f(x)=f(y)=N$.
\end{lemma}
\begin{proof}
Use the same parabolic for both inputs, regardless
of their last and first syllables. Factor
$x=p\cdot a$, $y=b\cdot q$ with $a,b\in W_I$,
$p,q^{-1}\in W^I$. Then
\[
 T_x T_y=\sum_{h\in W_I} [C_h](T_a T_b)\,S_I(p,h,q).
\]
For $\alpha=\ba_I(h)$ the scalar has degree at most
$\alpha$, with coefficient at that degree equal
to $\gamma^{W_I}_{a,b,h^{-1}}$. This follows by
the negative triangular changes on the two inputs.
Apply Lemma~\ref{lem:vthrough}. For a contribution at
degree $N$ one must have $h\sim_R^{W_I}a$ and
$h\sim_L^{W_I}b$. Thus $f(x)=f(p h)\ge N$ and
$f(y)=f(h q)\ge N$ by Lemma~\ref{lem:vtransport}
and the strict part of Lemma~\ref{lem:vthrough}.
Changing the two inputs to canonical vectors leaves
degree $N$ unchanged. A removed canonical input
gives zero.
\end{proof}

\subsection{Induced rows and the trace}\label{sub:vrows}
 
We use the basis of Lemma~\ref{lem:doublefree}.
For $D=I,A,B$ take $V$ to be the entire level $N$ of
$\HH_D$. Multiplication gives a bimodule map
\begin{equation}\label{eq:vimage}
       \HH_L\otimes_{\HH_D}V\otimes_{\HH_D}\HH_L
              \longrightarrow \mathcal Q_N
\end{equation}
since higher middle indices vanish in the quotient.
All initial images have degree at most zero by
Lemma~\ref{lem:vthrough}. A corrected image is bar
fixed, so its canonical coordinates are integers,
given exactly by the degree-zero vector of the
initial image. In particular, fix $(p,D,R)$ occurring
in~\eqref{eq:vrow} at $N$. For all $h\in R$ and
$q^{-1}\in W^D$ the corrected image is
\begin{equation}\label{eq:vpure}
           \begin{cases}
              C_{p h q} & \text{if } f(p h q)=N,\\
              0         & \text{otherwise}.
           \end{cases}
\end{equation}
Indeed for $D=I$ we have $p=1$, and for $D\ne I$
Lemma~\ref{lem:vtransport} gives the strict condition
on the earlier entries for the whole of $R$.
Consequently the nonzero images here have exactly
the prescribed first data and exhaust those data.
Lemma~\ref{lem:doublefree} makes their span a right
ideal in $\mathcal Q_N$. Use inversion for the left
assertion. Summing gives a two-sided ideal on $f=N$
in the quotient. This proves the ideal assertion needed
at the next stage of the downward induction.

Each image of~\eqref{eq:vimage} lies in this level
ideal, which contains all the specified middle indices.
The maps are jointly surjective even on the constant
integral lattices by~\eqref{eq:vpure}. As their matrices
are constant, they intertwine every coefficient operator.
Thus opposite coefficient operators commute on the level.

\begin{lemma}\label{lem:vtrace}
Suppose $f(w)=N$ and $w=p\cdot h\cdot q$ uses the
first attainment, with $h\in W_D$. Then
\begin{equation}\label{eq:vtrace}
 \deg\tau(C_w)\le-N,\qquad
 [v^{-N}]\tau(C_w)=\delta_{q,p^{-1}}\,
                         [v^{-N}]\tau_D(C_h).
\end{equation}
Here $\tau_D$ denotes the standard trace on $\HH_D$.
\end{lemma}
\begin{proof}
For every initial tensor used at this level one has
\[
             \tau(T_p C_h T_q)
                      =\delta_{q,p^{-1}}\tau_D(C_h).
\]
Indeed for $u\in W_D$ the trace on $T_p T_u T_q$
is $\delta_{p u,q^{-1}}$, and $p,q^{-1}\in W^D$
force $u=1$ for a nonzero contribution. In the full
algebra take the sum of the products supplied by the
corrected tensor in~\eqref{eq:vpure}. Its trace has
the prescribed bound and coefficient by {\rm(H1)}
in $W_D$ and strict negativity of the corrections.

It remains to subtract terms at higher canonical
indices. At any such value $M>N$ the initial products
in the expansion have degree at most $M-N$ in
$\mathcal Q_M$ by Lemma~\ref{lem:vthrough}. For the
original product the inequality is strict because
$f(p h)=N<M$. For the corrections it becomes strict
after multiplication by their scalars. In particular
each coefficient of an index at $M$ has degree less
than $M-N$ in the full algebra. By downward induction
its contribution to the trace has degree less than
$-N$, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:visual}]
The ideals just constructed show that $f$ weakly
increases down the two-sided preorder. By
Lemmas~\ref{lem:vproduct} and~\ref{lem:vtrace},
the two bounds of \cite[Lemma~4.1]{SeriesII} hold with
$\alpha=f$. Indeed the coefficient at an output of
value $N$ is unchanged in the quotient $\mathcal Q_N$.
Inversion invariance was proved in Section~\ref{sub:vdata}. Thus $f=\ba$ and we have {\rm(T)},
including cyclic symmetry. At a fixed level every
right step preserves the first data by~\eqref{eq:vpure}.
By~\eqref{eq:vtrace} there is at most one distinguished
element for given data $(p,D,R)$. It must be
$p d p^{-1}$ as asserted. It is an involution with
the indicated sign.

For $f(x)=f(y)=N$ take the constant term of the
trace of $C_x C_{y^{-1}}$. The two-sided ideal of
values at least $N$ excludes every lower output.
An output at $M>N$
does not contribute, by the strict input bound in
Lemma~\ref{lem:vproduct} at $M$. Hence
\[
       \delta_{xy}
         =\sum_{z:\, f(z)=\Delta(z)=N}
                             n_z\,\gamma_{x,y^{-1},z^{-1}}.
\]
Only a distinguished element with the right data of
$x$ can occur, by the right ideal assertion. Taking
$x=y$ proves that the indicated element occurs and
is below $x$ on the right. Calling this element $z$,
we have $\gamma_{z,x,x^{-1}}=\gamma_{x,x^{-1},z}\ne0$
by cyclic symmetry and $z=z^{-1}$. Thus $x$ is below
$z$ on the right as well. This proves the right partition.
For $x\ne y$ the sum has at most one nonzero term,
which must therefore vanish. This is P2 on the level.
The strict
input bound excludes contributions to P2 from other
levels. The left rule follows by inversion. We have
proved P15 by the constant maps~\eqref{eq:vimage}, so
\cite[Corollary~4.10]{SeriesII} gives {\rm(H1)--(H4)}.
These supply P1--P11 and P13--P15 in the usual
notation. In particular a word is two-sided equivalent
to its inverse via the distinguished involution.
For P12 use the restriction argument in
Section~\ref{sub:vdata}.

For ordered weights use the pointwise version of
\cite[Theorem~3.1]{SeriesII} in Section~\ref{sub:prior}.
The hypothesis gives a common integral realization
for both factors, and the integral case just proved
gives the ambient properties at that same weight.
A finite sign list in a factor pulls back to a finite
list of ambient forms, even when two of its simple
classes coincide in the ambient lattice. For the words
under consideration include the detector products for
the words, their inverses and their factor entries,
and all comparisons in~\eqref{eq:vheight}, including
ties. Lemma~\ref{lem:sign} now transfers the integral
identities. Use the detector for each one-sided
partition, then take their join for the two-sided
partition.
\end{proof}

\subsection{The reduction to finite pair exponents}\label{sub:vreduce}

Let $\mathcal M$ be the collection of maximal
2-spherical subsets of $S$. We take $\mathcal M=\{\varnothing\}$
if $S$ is empty. We always use restrictions of the
ambient weight. In particular two simple reflections
which are not conjugate in $W_D$ may still be assigned
equal weights by ambient conjugacy.

\begin{theorem}[Reduction to finite pair exponents]\label{th:twosph}
At any nonnegative integral weight, {\rm(H1)--(H4)}
hold in $W$ if and only if they hold in $W_D$ for every
$D\in\mathcal M$. The same equivalence holds for
P1--P15 at positive integral weights. Under these
hypotheses
\begin{equation}\label{eq:vmax}
 \ba(w)=\max\big\{\ba_D(h):D\in\mathcal M,\ h\in W_D,\
                             w=u\cdot h\cdot v\big\}.
\end{equation}
A factor attaining the maximum belongs to the
two-sided cell of $w$. In particular
\begin{equation}\label{eq:vrange}
                 \ba(W)=\bigcup_{D\in\mathcal M}\ba_D(W_D).
\end{equation}
The right equivalence is generated by the following moves.
\begin{enumerate}
\item Pass between $w$ and $w s$ for $s\in S$ if their
values are equal.
\item For $D\in\mathcal M$, $p\in W^D$, pass between
$p h$ and $p h'$ if $h\sim_R^{W_D}h'$.
\end{enumerate}
Use inversion on the left. Both formulas and the moves
hold also at ordered weights under the finite realization
hypothesis of Theorem~\ref{th:visual} on $\mathcal M$,
using one realizing ambient weight for all its members.
\end{theorem}
\begin{proof}
Necessity follows by restriction as in
Section~\ref{sub:vdata}. For sufficiency, if $S$ is
2-spherical then $\mathcal M=\{S\}$, the word itself
attains the maximum by {\rm(H1)}, and the second move
with $p=1$ gives the full right relation. Otherwise
choose $s,t$ with $m_{st}=\infty$ and take $A=S\setminus\{t\}$,
$B=S\setminus\{s\}$. Every 2-spherical set lies in
one of the two. All maximal 2-spherical subsets of
each smaller diagram lie in members of $\mathcal M$.
Induction on rank and Theorem~\ref{th:visual} give
the first assertions. No arrangement of the members
of $\mathcal M$ in a tree is needed.

A factor cannot have larger value than the whole
word by {\rm(H1)}, length additivity and parabolic
restriction. A block attaining~\eqref{eq:vheight}
is a factor with the value of the word. Repeat in
its parabolic until the diagram is 2-spherical.
This proves~\eqref{eq:vmax} and~\eqref{eq:vrange}.
At equal value the factor comparison is a two-sided
equivalence by {\rm(H1)}.

Both moves give right equivalences by {\rm(H1)} and
parabolic lifting. Conversely, at the first attaining
entry write $w=p\cdot h\cdot q$. Delete $q$ one
letter at a time. All intermediate words have the
same value because they still contain $h$. Two
elements with the same first data now have the form
$p h,p h'$ with $h,h'$ right equivalent in the
same smaller parabolic $W_E$, $E=I,A$ or $B$.
Lift a sequence of moves there. Simple steps lift
to simple steps at equal ambient value, since the
lift preserves right equivalence. A lift of a
parabolic move is a single parabolic move by
transitivity of shortest representatives. If its
index set $F$ is contained in a larger $D\in\mathcal M$,
write the representative as $p' u$ with $p'\in W^D$,
$u\in W_D\cap W^F$. The two middle elements prefixed
by $u$ are right equivalent in $W_D$, giving a move
of the stated kind. This proves the rule inductively.
For ordered parameters apply the ordered version at
each split, including restriction by finite tests.
\end{proof}

For instance a presentation diagram that is a four-cycle
with all four labels two gives a direct product of two
infinite dihedral groups. Its four maximal 2-spherical
subsets are its four edges. They cannot be the vertices
of a tree in which all the subsets containing any given
letter induce a connected subtree. Formula~\eqref{eq:vmax}
still applies and chooses one letter of greatest value
from each of the two dihedral words, omitting an empty
word.

\section{Common inversions and diagonal cuts}\label{sec:motions}
\subsection{Common inversions on the two sides of a parabolic}
\label{sub:grammotion}

Use the geometric representation of Section~\ref{sub:weight}.
An inequality between vectors is coordinatewise in the simple
roots. A negative vector has all coordinates nonpositive and
is nonzero. We use $c_{ij}=\cos(\pi/m_{ij})$ for $i\ne j$.
The first lemma has no rank restriction.

\begin{lemma}\label{lem:grammotion}
Let $y$ be shortest in $W_D y$ and $w\in W_D$.
Failure of length additivity in $y^{-1} w y$ is equivalent
to the existence of roots
\[
           \alpha,\ \beta=w\alpha\quad\text{in }
                                      \operatorname{Inv}(y).
\]
For each such pair there is a positive root $H$ in the
$W_D$-orbit of $\alpha$, outside the subsystem on $D$,
with $c_i=-(H,\alpha_i)\ge0$ for all $i\in D$. For
$J=\operatorname{supp}(w)$ one has
\begin{equation}\label{eq:grammotion}
          \frac{\alpha+\beta}{2}
           -\left(H+\sum_{i\in J}c_i\alpha_i\right)
             \in\sum_{i\in D}\mathbb R_{\ge0}\alpha_i .
\end{equation}
In particular if $D=S\setminus\{r\}$ and $J=D$, then
\begin{equation}\label{eq:gramstar}
             y^{-1}\left(\alpha_r+
                        \sum_{i\in D} c_{ri}\alpha_i\right)<0 .
\end{equation}
\end{lemma}

\begin{proof}
In appending $y$ to $y^{-1}w$, the latter product already
being reduced, failure is exactly the inversion of some
$w\alpha$ by $y^{-1}$ for $\alpha\in\operatorname{Inv}(y)$.
All roots of $W_D\alpha$ stay positive, since there is a
positive coordinate outside $D$. Choose $H$ minimizing the
length of its reflection $s_H$. If $(H,\alpha_i)>0$ then
$s_H\alpha_i$ is negative by its outside coordinates and
differs from $-\alpha_i$. This gives
$\ell(i s_H i)=\ell(s_H)-2$, contrary to the choice.

For $g\in W_D$ evaluate a reduced expression for $gH$
from right to left. If $u$ is the part already applied,
the next letter $i$ adds
$-2(H,u^{-1}\alpha_i)\alpha_i$, a nonnegative multiple
because $u^{-1}\alpha_i$ is a positive root on $D$.
At the first use of $i$ this increment is at least
$2c_i\alpha_i$ since its simple coefficient in
$u^{-1}\alpha_i$ is one. In particular the stabilizer
of $H$ in $W_D$ is generated by the $i$ with $c_i=0$.
Write $\alpha=gH$, $\beta=wgH$. The union of the
supports of $g,wg$ contains $J$. This proves
\eqref{eq:grammotion}.

In the last assertion write
$H=b\alpha_r+\sum_{i\in D}p_i\alpha_i$, with $b>0$,
$p_i\ge0$. Then
\begin{equation}\label{eq:gramcoordinates}
        p_i+c_i=b c_{ri}+
                     \sum_{j\in D\setminus\{i\}}p_j c_{ij}.
\end{equation}
Since $y^{-1}$ sends all simple roots in $D$ to positive
roots, \eqref{eq:grammotion} and~\eqref{eq:gramcoordinates}
give~\eqref{eq:gramstar}. Indeed $y^{-1}(\alpha+\beta)/2$ is negative, and
subtracting the positive images of the terms on $D$
and dividing by $b$ preserves negativity. One may retain
any of the additional nonnegative terms on the right
of~\eqref{eq:gramcoordinates}.
\end{proof}

\begin{lemma}\label{lem:commutingsupport}
Suppose every spherical subset has size at most two.
If $y$ is shortest in $W_D y$ and the support of
$w\in W_D$ contains a commuting pair $i,j$, then
$y^{-1}w y=y^{-1}\cdot w\cdot y$.
\end{lemma}

\begin{proof}
Otherwise use Lemma~\ref{lem:grammotion}. We have
$c_i^2+c_j^2\ge1$. Indeed the opposite strict inequality
makes the form positive definite on the span of
$H,\alpha_i,\alpha_j$. Their reflections then generate
a finite subgroup. They act orthogonally on this space
and fix its orthogonal complement pointwise, and the
geometric representation is discrete since every
nonidentity element takes some simple root to a
negative root. By \cite[Proposition~29]{Cass} a finite
subgroup lies in a conjugate of a spherical standard
parabolic. The images of $1-h$ for all elements $h$
therein lie in a common space of dimension at most two,
contradicting the independence of our three roots.

Let $\nu=H+c_i\alpha_i+c_j\alpha_j$.
Thus $(\nu,\nu)=1-c_i^2-c_j^2\le0$, whereas
\eqref{eq:grammotion} gives $y^{-1}\nu<0$.
Since $i,j$ commute we have $2\nu=H+ijH$.
Write $\lambda$ for the sum of the coordinates after
applying $y^{-1}$. We have $\lambda(\nu)<0$.
For two positive roots $\rho_0,\rho_1$ with inner
product $-b\le-1$, their sum cannot have negative
$\lambda$. Indeed order the two so that
$\lambda(\rho_1)\le\lambda(\rho_0)$. Set
$\rho_2=\rho_0+2b\rho_1$ and
$\rho_{n+1}=2b\rho_n-\rho_{n-1}$ for $n\ge2$.
These are roots by reflection, first in $\rho_1$
and then by $\rho_{n+1}=-s_{\rho_n}(\rho_{n-1})$,
since $(\rho_n,\rho_{n-1})=b$ for $n\ge2$ by induction.
From $\rho_2>\rho_1>0$ they increase strictly,
whereas $\lambda(\rho_2)<\lambda(\rho_1)<0$
and these values continue to decrease. This would
give infinitely many inversions of $y$. Apply this
to $H,ijH$, whose pairing is $1-2(c_i^2+c_j^2)\le-1$.
\end{proof}

\subsection{The last new letter}\label{sub:gramshape}

Two elementary positivity observations will be useful.
A nonzero vector $v\ge0$ with
$(v,\alpha_i)\le0$ for all simple roots stays nonnegative
under $W$. Indeed each letter applied from right to left
in a reduced expression adds a nonnegative multiple of
its root, as in the proof of Lemma~\ref{lem:grammotion}.
Also suppose $v\ge0$ is nonzero and supported on a triple
of pairwise finite exponents, with $(v,v)\le0$.
Then all its translates are nonnegative. For the subgroup
on the triple, a first negative coordinate after a simple
reflection would give strictly positive norm. The other
two coordinates span a positive definite space and the
cross terms with the negative coordinate are nonnegative.
For the whole group take the parabolic prefix on the
triple before applying the inverse to $v$. The remaining
inverse sends each of the three simple roots to a positive
root.

\begin{lemma}\label{lem:gramshape}
Assume that $S$ is 2-spherical, $|S|\ge4$, and that no
triple is spherical. Suppose $S$ contains a commuting
pair, $D=S\setminus\{r\}$ and $D$ contains no commuting
pair. Let $y$ be shortest in $W_D y$. If
$w\in W_D$ has support $D$ and $y^{-1} w y$ is not
length-additive, then up to renaming
\begin{equation}\label{eq:gramshape}
 \begin{gathered}
  S=\{r,s,i,j\},\quad m_{rs}=2,\qquad
  m_{ri}=m_{rj}=3,\qquad m_{si},m_{sj}\ge6,\quad m_{ij}\ge3,\\
  w=i s j,\qquad
  \operatorname{Inv}(i y)\cap\operatorname{Inv}(s j y)
                            =\{\alpha_r\}.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
There is exactly one $s\in D$ commuting with $r$. Two
would give a spherical triple since all exponents are
finite. Use Lemma~\ref{lem:grammotion}, retaining from
\eqref{eq:gramstar} just two further indices $i,j\in D$.
The vector
\[
        v=\alpha_r+c_{ri}\alpha_i+c_{rj}\alpha_j
\]
has negative image under $y^{-1}$ since the omitted
roots in $D$ have positive images. Hence
\[
      0<(v,v)=1-c_{ri}^2-c_{rj}^2-2c_{ri}c_{rj}c_{ij}.
\]
The three cosines are at least $1/2$. If either exponent
to $r$ were at least four, its cosine would be at least
$1/\sqrt2$, contradicting the strict inequality.
Thus $m_{ri}=m_{rj}=3$. A third such neighbour $k$
would give the vector
$\alpha_r+(\alpha_i+\alpha_j+\alpha_k)/2$ with negative
image. Its reflection by $r$ is half the sum of these
four simple roots, with every simple pairing nonpositive.
This contradicts the first positivity observation.
We are in rank four. The two bounds six follow by
excluding finite triples containing $r,s$.

For the rest of the proof abbreviate the four simple
roots by their letters when writing vectors. The vector
\[
                      r+(i+j+s)/2
\]
cannot have negative image either. Its reflection by $r$
is $(i+j+s)/2$, with every simple pairing nonpositive.
Suppose the root $H$ in Lemma~\ref{lem:grammotion} is
different from $\alpha_r$. Then $rH$ is positive, so
in~\eqref{eq:gramcoordinates} one has $p_i+p_j\ge b$.
Consequently $p_s+c_s\ge\sqrt3\,b/2$. Keeping this
term in the proof of~\eqref{eq:gramstar} gives precisely
the contradiction just noted. Thus $H=\alpha_r$.

Consider any pair $\alpha,\beta=w\alpha$ of the lemma,
obtained by applying two reduced products in $W_D$ to
$\alpha_r$. Both $i$ and $j$ must occur between these
two products by full support, and the coordinates grow
monotonically in each product. The first effective move
is by $i$ or $j$, giving $r+i$ or $r+j$. After $r+i$,
a move by $j$ adds at least $2j$. This is impossible
because $r+i+j$ has all simple pairings nonpositive and
would have negative image under $y^{-1}$. A move by $s$
adds at least $\sqrt3\,s$. Since the two products
together use $i$ and $j$, their average would then force
$r+(i+j+s)/2$ to have negative image. Interchange $i,j$
for the other first move. There is thus at most one
effective move in either product.

We may take $\alpha=r+j$ and $\beta=r+i$. The stabilizer
of $\alpha_r$ in $W_D$ is $\langle s\rangle$, so full
support forces $w=i s j$. Its expression has no braid,
hence fixes this orientation. In the inversion sets in
\eqref{eq:gramshape} the parts on $D$ are disjoint,
since $i\cdot s\cdot j$ is reduced. Each common external
root has the form $i\beta=sj\alpha$ for a pair as above,
and conversely. The only such root is $\alpha_r$.
\end{proof}

\begin{example}\label{ex:gramshape}
The exception in Lemma~\ref{lem:gramshape} does occur.
In the diagram below take $y=r w_{\{i,j\}}$.
A missing edge denotes exponent two and unlabelled
edges have exponent three.
\[
\begin{tikzpicture}[baseline=-2pt,scale=.92,
every node/.style={font=\small}]
\coordinate (r) at (-2.05,0);
\coordinate (s) at (2.05,0);
\coordinate (i) at (0,.83);
\coordinate (j) at (0,-.83);
\draw (r)--(i)--node[above right] {$6$} (s)
      --node[below right] {$6$} (j)--(r) (i)--(j);
\foreach \v/\pos in {r/left,s/right,i/above,j/below}
  \fill (\v) circle (2pt) node[\pos] {$\v$};
\end{tikzpicture}
\]
The inversions of $y$ are $\alpha_r$ and the images
under $r$ of the three positive roots on $\{i,j\}$.
Thus $y$ is left minimal for $D=\{s,i,j\}$ and
$\operatorname{Inv}(y)$ contains both
$\alpha_r+\alpha_i$ and $\alpha_r+\alpha_j$.
The element $i s j$ takes the second of these roots
to the first, so the product $y^{-1}(i s j)y$ loses length.
The next argument shows why this loss cannot give a
top degree in the diagonal test.
\end{example}

\subsection{The degree saved at a descent}\label{sub:gramexclude}

For a root $\rho$ write $l_L(\rho)=L(s)$ where its
reflection is conjugate to $s\in S$. Thus $l_L$ is
constant on root orbits. Write
\[
  P(w,y)=\{\alpha\in\operatorname{Inv}(y):
                       w\alpha\in\operatorname{Inv}(y)\},
  \qquad
  \delta_L(w)=\max\big(\{0\}\cup
       \{L(i):i\in\mathcal L(w)\mathbin{\triangle}\mathcal R(w)\}\big).
\]

\begin{lemma}[Weighted form of the Chen--Hu bound]\label{lem:gramlength}
Take positive integral weights. For $A,B\in W$ put
$\mathcal I=\operatorname{Inv}(A)\cap\operatorname{Inv}(B)$.
There is a subset $\mathcal R\subseteq\mathcal I$ with
$|(\alpha,\beta)|<1$ for all distinct $\alpha,\beta\in\mathcal R$
such that
\begin{equation}\label{eq:gramlengthCH}
 \deg(T_{A^{-1}}T_B)=\sum_{\alpha\in\mathcal R}l_L(\alpha).
\end{equation}
In particular
\[
       \deg(T_x T_y)
              \le \frac{L(x)+L(y)-L(xy)}{2}
              =\sum_{\rho\in\operatorname{Inv}(x^{-1})
                         \cap\operatorname{Inv}(y)}
                         l_L(\rho).
\]
For $y$ shortest in $W_Dy$ and $w\in W_D$ this gives
\[
      \deg(T_{y^{-1}}T_w T_y)
                       \le\sum_{\alpha\in P(w,y)} l_L(\alpha).
\]
\end{lemma}
\begin{proof}
Use the root construction of
\cite[Theorem~B.1 and (B.2)]{CHbound} with the termwise
weight refinement of
\cite[round~1, implications, \S5]{TangArchive}.
In the notation
$N(u)=\{\alpha>0:u\alpha<0\}=\operatorname{Inv}(u^{-1})$,
a term of $[T_z]T_xT_y$ gives a set in $N(y)\cap N(z)$
satisfying the strict pairwise bound. Each fold contributes
one root in the class of its letter. In fact (B.2)
retains or reflects each old root and adjoins the new
simple root, preserving all old weights. The factors
$v^{L(i)}-v^{-L(i)}$ have positive leading coefficients,
so the maximum of these weight sums gives the degree.

Use standard orthogonality and cyclicity to write
\[
     [T_z]T_{A^{-1}}T_B=[T_{B^{-1}}]T_{z^{-1}}T_{A^{-1}}.
\]
Applying the construction to an attaining term on the
right gives precisely the common inversions in the
assertion as the allowed set. The identity involving
$L(xy)$ follows by counting the walls crossed by the
galleries of $x$ and $y$ in succession. A wall crossed
twice contributes twice its weight to the difference.
For the last assertion take $x=y^{-1}w$. By minimality
\[
 \operatorname{Inv}(x^{-1})=\operatorname{Inv}(w^{-1})
                   \sqcup w^{-1}\operatorname{Inv}(y).
\]
Only the second part can meet $\operatorname{Inv}(y)$,
and its intersection is $P(w,y)$.
\end{proof}

\begin{lemma}\label{lem:gramexclude}
Assume the step hypotheses of Theorem~\ref{th:gramtest}.
Let $D\subseteq S$ be such that $W_D$ satisfies
P4, P8 and the factor formula. If $x=U\cdot y$ is a
shortest counterexample to~\eqref{eq:gramtest}, with
parabolic prefix $U$ on $D$ of support $D$, then
some $w\in W_D$ of full support there satisfies
\begin{equation}\label{eq:gramsaving}
       \sum_{\alpha\in P(w,y)} l_L(\alpha)>
                                \delta_L(w).
\end{equation}
In particular no such counterexample exists under
the diagram conditions of Lemma~\ref{lem:gramshape}.
\end{lemma}

\begin{proof}
Use the notation of Lemma~\ref{lem:gramcut} and refine
the choice of lift made there.
Work in the quotient of $\HH_D$ by the canonical ideal of
intrinsic values greater than $N$, and denote its images by
a hat. All standard images have degree at most zero in
the surviving standard basis, by triangularity. For
$h=T_{U^{-1}}T_U$ let $h''$ be the lift of $\widehat h$
using only these surviving standard indices. It has
degree less than $N$, as does the canonical lift $h'$
in that proof. Their difference is a sum of $C_z$ with
$\ba_D(z)>N$, with coefficients of degree less than $N$.
For every $K\subseteq D$ a term of this difference has
image under $g\Pi_K$ of degree less than
$N+(N-\ba_D(z))<N$ by~\eqref{eq:gramcut}.
The alternating sum in Lemma~\ref{lem:gramcut} therefore
shows that the full-support part of $h''$ still has
image of degree $N$ under $g$.

For $i\in D$ set $a=L(i)$. In the surviving standard
basis both left and right multiplication by
$v^{-a}\widehat T_i$ differ from the respective diagonal
descent indicators by matrices of degree at most $-a$.
This follows from the simple multiplication formula, even
if the adjacent index is discarded. Moreover
\[
   v^{-a}\widehat T_i\widehat h,\quad
   \widehat h\,v^{-a}\widehat T_i
       \ \equiv\
   {\bf1}_{i\in\mathcal R(U)}\,\widehat h
                     \pmod{\deg<N-a}.
\]
Indeed in each product the adjacent term is $v^{-a}$
times a standard product with one input $U$ or $U^{-1}$,
of intrinsic value less than $N$. This product has degree
less than $N$ by P4, P8 and triangularity. The remaining
error on a descent is $-v^{-2a}\widehat h$.
As $\deg\widehat h<N$, comparison with the diagonal
indicators proves
\[
 \deg [T_w]h''<N-a
  \quad\text{unless}\quad
 {\bf1}_{i\in\mathcal L(w)}={\bf1}_{i\in\mathcal R(w)}
                         ={\bf1}_{i\in\mathcal R(U)} .
\]
In particular this strict bound holds for
$i\in\mathcal L(w)\mathbin{\triangle}\mathcal R(w)$.
For a full-support index $w$ the coefficient thus
has degree strictly less than $N-\delta_L(w)$, using
$\deg h''<N$ when the two descent sets agree.
After applying $g$ it can contribute in degree $N$
only under~\eqref{eq:gramsaving}, by
Lemma~\ref{lem:gramlength}. This proves the first claim.

In Lemma~\ref{lem:gramshape} the only possible pair is
$\alpha=r+j,\ \beta=r+i$, in the root notation there.
Indeed each pair gives a common inversion in
\eqref{eq:gramshape} and is recovered from it.
The sum on the left of~\eqref{eq:gramsaving} is thus
at most $L(r)=L(i)$. The word $i s j$ has just one
occurrence of $i$ and $i$ does not commute with $s$.
Consequently $\delta_L(w)\ge L(i)$ and the strict
inequality is impossible.
\end{proof}

\end{document}